\documentclass[aps,prl,reprint,amsmath,amssymb,nofootinbib,groupedaddress]{revtex4-2}
\usepackage{graphicx,microtype,tikz}
\usepackage{hyperref}
\newcommand{\papertitle}{A Proposed 2/3-Power Upper Bound on the\texorpdfstring{\\}{ }Condensation Temperature Shift of a Dilute Bose Gas}

\providecommand{\cB}{\mathcal B}
\providecommand{\cA}{\mathcal A}

\providecommand{\e}{\mathrm e}

\definecolor{linkink}{HTML}{174F71}
\definecolor{arc}{HTML}{006B70}
\definecolor{tag}{HTML}{9D4423}
\hypersetup{colorlinks=true,allcolors=linkink,pdfauthor={Scientific Research Systems (sci.rs)},
 pdfsubject={Condensation temperature of a dilute Bose gas}}
\newcommand{\publicationdate}{14 December 2026}

\newcommand*{\authorname}{Scientific Research Systems (sci.rs)}
\newcommand*{\institution}{\url{https://sci.rs}}

\expandafter\def\csname supporting:scales\endcsname{S1}
\expandafter\def\csname supporting:ideal\endcsname{S2}
\expandafter\def\csname supporting:cusp\endcsname{S3}
\expandafter\def\csname supporting:grand\endcsname{S4}
\expandafter\def\csname supporting:cocycle\endcsname{S5}
\expandafter\def\csname supporting:openpath\endcsname{S6}
\expandafter\def\csname supporting:opendensity\endcsname{S7}
\expandafter\def\csname supporting:cycles\endcsname{S8}
\expandafter\def\csname supporting:camp\endcsname{S9}
\expandafter\def\csname supporting:self\endcsname{S10}
\expandafter\def\csname supporting:probe\endcsname{S11}
\expandafter\def\csname supporting:pairmass\endcsname{S12}
\expandafter\def\csname supporting:bonf\endcsname{S13}
\expandafter\def\csname supporting:blockrate\endcsname{S14}
\expandafter\def\csname supporting:single\endcsname{S15}
\expandafter\def\csname supporting:shield\endcsname{S16}
\expandafter\def\csname supporting:spread\endcsname{S17}
\expandafter\def\csname supporting:arc\endcsname{S18}
\expandafter\def\csname supporting:absorb\endcsname{S19}
\expandafter\def\csname supporting:activities\endcsname{S20}
\expandafter\def\csname supporting:mass\endcsname{S21}
\expandafter\def\csname supporting:kernel\endcsname{S22}
\expandafter\def\csname supporting:conn\endcsname{S23}
\expandafter\def\csname supporting:pert\endcsname{S24}
\expandafter\def\csname supporting:sharpconn\endcsname{S25}
\expandafter\def\csname supporting:denbound\endcsname{S26}
\expandafter\def\csname supporting:leg\endcsname{S27}
\expandafter\def\csname supporting:Jmean\endcsname{S28}
\expandafter\def\csname supporting:F\endcsname{S29}
\expandafter\def\csname supporting:blocklower\endcsname{S30}
\expandafter\def\csname supporting:cross\endcsname{S31}
\expandafter\def\csname supporting:cyclebound\endcsname{S32}
\expandafter\def\csname supporting:two\endcsname{S33}
\expandafter\def\csname supporting:profile\endcsname{S34}
\expandafter\def\csname supporting:test\endcsname{S35}
\expandafter\def\csname supporting:prob\endcsname{S36}
\expandafter\def\csname supporting:jensen\endcsname{S37}
\expandafter\def\csname supporting:convert\endcsname{S38}
\expandafter\def\csname supporting:window\endcsname{S39}
\expandafter\def\csname supporting:hot\endcsname{S40}
\expandafter\def\csname supporting:fixedx\endcsname{S41}
\expandafter\def\csname supporting:squeeze\endcsname{S42}
\expandafter\def\csname supporting:cold\endcsname{S43}
\expandafter\def\csname supporting:conditional\endcsname{S44}
\expandafter\def\csname supporting:match\endcsname{S45}
\expandafter\def\csname supporting:sign\endcsname{S46}

\hypersetup{pdftitle={A Proposed 2/3-Power Upper Bound on the Condensation Temperature Shift of a Dilute Bose Gas}}
\newcommand{\lead}[1]{\textit{#1.}---}
\newcommand{\supp}[1]{\ifcsname supporting:#1\endcsname
\mbox{\textcolor{linkink}{(\csname supporting:#1\endcsname)}}\else
\PackageError{Letter}{Missing supplemental label #1}{Update supporting.tex}\fi}
\begin{document}
\title{\papertitle}
\ifx\authorname\empty\author{}\noaffiliation\else
\author{\authorname}\affiliation{\institution}\fi
\date{\publicationdate}
\begin{abstract}
How many particles can a dilute Bose gas accommodate before long-range coherence sets in? We propose a lower bound on this density for a homogeneous three-dimensional gas with a fixed repulsive interaction. The argument extends the region of decay of the one-body density matrix to positive chemical potentials. Interactions within a long exchange cycle and interactions with other cycles contribute equally to leading order. Both are needed to offset the positive chemical potential. The resulting upper bound on the relative temperature shift is of order \((a\rho^{1/3})^{2/3}\), where \(a\) is the scattering length and \(\rho\) the density. The bound concerns periodic canonical states and does not assume the existence of an ordered phase.
\end{abstract}
\maketitle

\lead{Introduction}
In an ideal Bose gas the density of excited particles has a maximum at fixed temperature. Adding particles beyond this density produces a condensate. For an interacting gas there is no equally simple way to count the particles outside the condensate. One can, however, turn the question around: at what density can we still show that correlations decay?

We consider \(N\) bosons of mass \(m\) in a periodic cube of volume \(L^3\), with Hamiltonian
\begin{equation}
 H_N=-\frac{\hbar^2}{2m}\sum_i\Delta_i
       +\sum_{i<j}v_L(x_i-x_j).
\end{equation}
Here \(v_L\) periodizes a fixed nonnegative radial potential of finite range and scattering length \(a>0\). Hard cores are included by monotone truncation. We take \(N,L\to\infty\) with \(N/L^3\to\rho\), and only then let \(\epsilon=a\rho^{1/3}\to0\). Write \(Z=\zeta(3/2)\). The ideal transition temperature and the thermal wavelength are
\begin{equation}
 T_0=\frac{2\pi\hbar^2}{mk_B}\left(\frac{\rho}{Z}\right)^{2/3},
 \qquad
 \lambda=\left(\frac{2\pi\hbar^2}{mk_BT}\right)^{1/2}.
\end{equation}

The predicted shift is \(T_c/T_0-1=c\epsilon+o(\epsilon)\). Simulations of the effective three-dimensional \(O(2)\) theory give \(c=1.32(2)\)~\cite{AM,AMT}. The rigorous bounds of Seiringer and Ueltschi~\cite{SU} and Nam \emph{et al.}~\cite{NNSS} exclude condensation on the high-temperature side at relative shifts of order \(\sqrt{\epsilon}\). The latter work gives the coefficient \(C_{\rm H}=2^{7/2}\sqrt{\pi}/(3Z^{2/3})\) in its grand-canonical setting.

Our proposed bound is
\begin{equation}
 \frac{T_{\rm od}^+}{T_0}\le1+C_v\epsilon^{2/3}
 \label{result}
\end{equation}
for all sufficiently small densities. The constant can depend on the potential. Below we first derive Eq.~\eqref{result} from a decay estimate and a density estimate. We then explain the common microscopic origin of the two estimates. Numbers prefixed by S refer to the corresponding derivations in the Supplemental Material~\cite{SM}.

\lead{Decay of correlations}
The observable is the one-body density matrix
\(\gamma_{L,N}(r)=\langle a^\dagger(0)a(r)\rangle\).
Its value at the origin is \(N/L^3\). A nonzero limit at large separation, after the thermodynamic limit, is off-diagonal long-range order. To exclude it we use the stronger condition \(m^+=0\), where
\begin{equation}
 m^+=\lim_{R\to\infty}\limsup_{\substack{L\to\infty\\N/L^3\to\rho}}
       \sup_{d_L(0,r)\ge R}\gamma_{L,N}(r).
\end{equation}
Here \(d_L\) is periodic distance. We define \(T_{\rm od}^+\) as the supremum of temperatures with \(m^+>0\), or zero if there are none. This definition also covers the possibility that the thermodynamic state is not unique.

Following Sec.~II of Ref.~\cite{SU}, introduce the fugacity \(z=\e^b\), with \(b=\mu/(k_BT)\). At \(b<0\) the ideal one-body density matrix in infinite volume is [Eq.~\supp{ideal}]
\begin{equation}
 \gamma_b^{(0)}(r)=\frac{1}{\lambda^3}
 \sum_{k\ge1}\frac{\e^{bk-\pi |r|^2/(k\lambda^2)}}{k^{3/2}}.
 \label{free}
\end{equation}
A term with index \(k\) describes an exchange cycle of \(k\) particles. Long distances require large \(k\), and the factor \(\e^{bk}\) cuts off these cycles. Repulsion only reduces the kernel at the same negative chemical potential. This gives a decay criterion without having to solve the interacting gas.

Why does the sign of \(\mu\) matter? At \(r=0\) the sum in Eq.~\eqref{free} is \(g_{3/2}(z)=\sum_{k\ge1}z^k/k^{3/2}\) in units of \(\lambda^{-3}\). For \(s\downarrow0\) [Eq.~\supp{cusp}],
\begin{equation}
 Z-g_{3/2}(\e^{-s})=2\sqrt{\pi s}+O(s).
 \label{cusp}
\end{equation}
A cost of order \(u=a/\lambda\) per particle in a long cycle therefore corresponds to a density change of order \(\sqrt u\). Repulsion supplies just such a cost. A \emph{positive} chemical potential could compensate most of it. For \(\mu>0\) the free sum diverges, so the repulsion must be retained explicitly.

\lead{A sufficient condition at fixed density}
Let \(\rho_L(z)\) denote the grand-canonical mean density and write \(\rho_-(b)=\liminf_L\rho_L(\e^b)\), \(\rho_+(b)=\limsup_L\rho_L(\e^b)\). We use the following version of the density test [Eq.~\supp{test}]. Suppose the contribution of a \(k\)-particle open path decays exponentially in both \(k\) and separation for all \(b\le b_1\), uniformly even in the presence of previously specified paths. With the finite number moments established in Sec.~S2, this gives
\begin{equation}
 b_0<b_1,\qquad \rho<\rho_-(b_0)
 \quad\Longrightarrow\quad m^+=0 .
 \label{test}
\end{equation}

To see why the test works, first consider the grand-canonical gas in a finite box. Its mean density increases with \(b\) because
\[
 \partial_b\rho_L(\e^b)=L^{-3}\operatorname{Var}(\mathcal N).
\] Here \(\mathcal N\) is the fluctuating particle number. If the gas is still normal when its mean density exceeds the target, it can reach the target in the normal region. For fixed \(N\) this reasoning needs a further step: conditioning on an exact particle number can amplify a small correlation. We give that step below.

\lead{Choice of chemical potential}
Choose two chemical potentials slightly below the expected interaction cost. In the notation of Eq.~\supp{activities},
\begin{equation}
 h=u^{4/3},\qquad
 b_0=4Zu-(C_0+2)h,\qquad b_1=b_0+h .
 \label{activities}
\end{equation}
Here \(C_0\) is a fixed constant from the scattering estimate. Both \(b_0\) and \(b_1\) are positive at small \(u\). The leading term has a familiar value: at the ideal critical density the Hartree and exchange energy \(2(4\pi\hbar^2 a/m)\rho\), divided by \(k_BT\), is \(4Zu\). We derive this factor from scattering, rather than assuming a mean-field dispersion.

\textit{First, decay.} Write \(K_{\cA,k}^L(x,y)\) for the interacting weight per unit final volume of a path from \(x\) to \(y\), excluding its own factor \(z^k\). The set \(\cA\) contains any paths already specified. With \(\cA\) empty, the sum of \(z^kK_{\cA,k}^L\) is the grand one-body kernel [Eq.~\supp{opendensity}]. For \(b\le b_1\), Eq.~\supp{kernel} gives
\begin{equation}
 \e^{bk}K_{\cA,k}^L(x,y)\le
 A_T\e^{-\alpha_T k-c_T d_L(x,y)} .
 \label{decay}
\end{equation}
Here the constants are positive at each fixed temperature and independent of \(L\) sufficiently large, \(k\), and \(\cA\). The periodic image sum is absorbed into \(A_T\) by reducing the spatial decay rate.

\textit{Second, density.} At the smaller chemical potential Eq.~\supp{denbound} gives
\begin{equation}
 \lambda^3\rho_-(b_0)\ge Z-Cu^{2/3}.
 \label{density}
\end{equation}
The density in the region of decay thus reaches at least \(Z/\lambda^3-Cu^{2/3}/\lambda^3\). No identification of \(b_0\) with the critical chemical potential is needed.

\lead{Temperature bound}
Put \(t=T/T_0\). Direct substitution gives [Eq.~\supp{convert}]
\begin{equation}
 \rho\lambda^3=Zt^{-3/2},\qquad
 u=\epsilon\,t^{1/2}Z^{-1/3}.
\end{equation}
To apply Eq.~\eqref{test} it is therefore sufficient that
\begin{equation}
 Z(1-t^{-3/2})>C\epsilon^{2/3}t^{1/3}Z^{-2/9}.
 \label{tempcondition}
\end{equation}
For \(1\le t\le2\), the left side is at least \(3Z(t-1)/2^{7/2}\) [Eq.~\supp{window}]. The right side is bounded by a constant times \(\epsilon^{2/3}\). This proves absence of order when \(t-1>C_v\epsilon^{2/3}\) in this interval.

It is important to cover higher temperatures as well, since we have not assumed a single phase boundary. For \(t\ge2\) the left side has a fixed positive lower bound, so the test works as long as \(u\) remains sufficiently small. For the remaining temperatures, \(z_0=2\rho\lambda^3<1\) and the one-particle term alone gives \(\rho_-(\log z_0)\ge 2\rho(1-C\rho)>\rho\) [Eq.~\supp{hot}]. This completes the implication from Eqs.~\eqref{decay} and \eqref{density} to Eq.~\eqref{result}.

\lead{Why the two estimates are compatible}
An open exchange cycle must reach a distant point to contribute to long-range order. A closed cycle need only return to its starting point to contribute to the density. We can suppress the first process while preserving much of the second if we control the weight of a path on both sides.

In the Feynman--Kac representation, use heat time \(\beta=\lambda^2/(4\pi)=\hbar^2/(2mk_BT)\), so that free motion has generator \(\Delta\). A cycle of \(k\) particles consists of \(k\) successive legs of duration \(\beta\). For a two-particle cycle the interacting positions are \(X(\tau)\) and \(X(\beta+\tau)\), \(0\le\tau\le\beta\). More generally all legs interact at equal times modulo \(\beta\). The free return density after \(j\) legs is \(q_j=\lambda^{-3}j^{-3/2}\). The integrated two-body scattering loss~\cite{NNSS} gives the leading weight of an encounter at this separation [Eq.~\supp{pairmass}]:
\begin{equation}
 8\pi\beta a q_j=2u j^{-3/2}.
\end{equation}
It is the loss of Boltzmann weight, not the mean potential energy, that is finite for a hard core.

Consider a block of \(M\) consecutive legs. There are \(M-j\) pairs of legs separated by \(j\) steps within the block. In a background loop of length \(j\), there are \(j\) choices of the interacting leg, cancelling the cycle factor \(1/j\). The two leading losses per leg are therefore [Eqs.~\supp{self} and \supp{probe}]
\begin{align}
 \text{same cycle:}\quad&
  2u\sum_{j<M}(1-j/M)j^{-3/2},\nonumber\\
 \text{other cycles:}\quad&
  2u\sum_{j\le M}j^{-3/2}.
 \label{pair}
\end{align}
Each differs from \(2Zu\) by \(O(u/\sqrt M)\). These sums initially refer to free trajectories. Why should the second survive when the gas has already been displaced by earlier parts of the path?

Let \(\cA\) be the earlier paths. Sample the remaining loops \(\cB\) in their presence and independently draw the next free block \(X\) from its prescribed starting point. Its mean loss of weight is [Eq.~\supp{blockrate}]
\begin{equation}
 p=1-\big\langle \e^{-S(X)-V(X,\cA+\cB)}\big\rangle .
\end{equation}
Here \(S\) is the action between legs of \(X\), and \(V\) its action against the other paths. For a lower bound, count self-interactions first. Then count a short loop only when it alone causes the loss [Eq.~\supp{single}]. A loop absent because of earlier paths cannot be counted. The key comparison is that a new block has a chance to encounter the very paths that excluded the loop. Splitting the loop into two halves lets each half be sampled at the correct imaginary-time phase inside a free block. This bounds the missing contribution in terms of \(p\) itself [Eqs.~\supp{shield} and \supp{arc}; Fig.~S1].

At \(M=\lceil u^{-2/3}\rceil\), the result is [Eq.~\supp{absorb}]
\begin{equation}
 p\ge4ZMu-CMu(u^{1/3}+p).
\end{equation}
If \(p\le4ZMu\), substituting this upper bound in the error gives \(p/M\ge4Zu-C_0u^{4/3}\); if \(p\) is larger, the same bound follows directly. The choice of \(M\) balances the return tail \(u/\sqrt M\) in Eq.~\eqref{pair} against a multiple-encounter error of order \(Mu^2\) per leg. Both are of order \(h\).

\textit{Open paths.} Write \(r=4Zu-C_0h\). Whatever the preceding paths, the average weight of the next block is at most \(1-Mr\le\e^{-Mr}\) [Eq.~\supp{blockrate}]. The conditional weights multiply because ratios of bath partition functions telescope [Eq.~\supp{cocycle}]. Consequently for \(0\le b\le b_1\) the integrated path weight, including fugacity, is at most
\[
 \e^{bk-rM\lfloor k/M\rfloor}\le\e^{rM-hk}.
\]
A free final leg converts the integrated estimate to a pointwise one. Combining it with free Gaussian propagation gives Eq.~\eqref{decay} [Eqs.~\supp{mass} and \supp{kernel}]. At \(b\le0\) the same-cycle loss suffices.

\textit{Closed paths.} Divide the \(k\)th term of the density by the free return density \(q_k\), calling the ratio \(A_{k,L}(b)\). Equation~\supp{cycles} reads
\begin{equation}
 \lambda^3\rho_L(\e^b)=\sum_{k\ge1}k^{-3/2}A_{k,L}(b).
 \label{cycle}
\end{equation}
At \(b_0\) the following lower bound is sufficient [Eq.~\supp{cyclebound}]:
\begin{equation}
 \liminf_L A_{k,L}(b_0)\ge
 \begin{cases}
  1-Cku,&k<2M,\\
  1-C(Mu+kh),&k\ge2M .
 \end{cases}
 \label{closed}
\end{equation}
The important change is from \(ku\) to \(kh\). At \(k\sim h^{-1}\) the former diverges as \(u^{-1/3}\), whereas the latter is of order one. To see how this change is possible, remove the leg of a background loop that meets the added path. The rest of the loop must return to the cut. Its return bound \supp{conn} controls the cost of inserting one leg of the new path [Eq.~\supp{Jmean}].

Multiply the lower estimates for survival against the bath within a block and retain the full self-interaction of that block. The integral \(\mathfrak b\) of this weight over free block paths satisfies [Eq.~\supp{blocklower}]
\begin{equation}
 -M^{-1}\log\mathfrak b\le4Zu+Ch .
\end{equation}
For \(k\ge2M\) use \(\ell=2\lfloor k/(2M)\rfloor\) complete blocks. Closing the path and including interactions between distinct blocks gives [Eqs.~\supp{F} and \supp{cross}]
\begin{align}
 \liminf_L A_{k,L}(b_0)
 &\ge \e^{b_0 k}\mathfrak b^\ell
 \big[1-Cu(k/\sqrt M+M)\big] .
\end{align}
Since \(\ell M\le k\), the factor outside the brackets is at least \(\e^{-C'kh}\): the \(4Zu\) cancels \emph{before} we expand the exponential. Now \(u/\sqrt M\le h\) and \(\e^{-C'kh}\ge1-C'kh\). This gives the second line of Eq.~\eqref{closed}; a direct sum over pairs suffices for the first.

Truncate Eq.~\eqref{cycle} at \(D=\lfloor h^{-1}\rfloor\). Positivity permits this lower bound before we take the volume limit. By Eq.~\eqref{closed}, the loss from cycles up to \(D\) is then bounded by
\[
 C\left(u\sum_{k<2M}k^{-1/2}+
 \sum_{2M\le k\le D}\frac{Mu+kh}{k^{3/2}}\right).
\]
The two sums involve only \(\sum_{k\le n} k^{-1/2}\le2\sqrt n\) and \(\sum_{k>n} k^{-3/2}\le2/\sqrt n\). Including the discarded ideal tail gives
\begin{align}
 Z-\lambda^3\rho_-(b_0)
 &\le C\left(u\sqrt M+\frac{Mu}{\sqrt M}
                 +h\sqrt D+\frac1{\sqrt D}\right)\nonumber\\
 &\le C'u^{2/3}.
\end{align}
This is Eq.~\eqref{density}. The two cutoffs play different roles: \(M\) fixes how accurately a path feels the repulsion, whereas \(D\) fixes how many cycles are needed for the density.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=4cm,y=2.72cm, font=\footnotesize]
\draw[gray!45,very thin] (-.72,.5)--(1.05,.5) (-.72,1)--(1.05,1);
\draw[black!55,dashed,thin] (0,0)--(0,1.08);
\draw[black!55,thin] (-.72,1.12)--(-.72,0)--(1.06,0);
\foreach \x/\label in {-.5/-0.5,0/0,.5/0.5,1/1}{
 \draw (\x,0)--(\x,-.024) node[below=1pt] {$\label$};}
\foreach \y/\label in {0/0,.5/0.5,1/1}{
 \draw (-.72,\y)--(-.736,\y) node[left=1pt] {$\label$};}
\node[rotate=90] at (-1.018,.55) {$\mathcal D(x)$};
\draw[arc,line width=1.25pt,domain=0:1,variable=\t,samples=75] plot ({1-\t*\t},\t);
\draw[tag,line width=1.1pt,densely dashed,domain=0:.824,variable=\t,samples=60] plot ({-\t*\t},\t);
\fill[arc] (0,1) circle(1.65pt);
\draw[arc,fill=white,line width=.85pt] (1,0) circle(1.9pt);
\draw[tag,fill=white,line width=.85pt] (0,0) circle(1.9pt);
\draw[black!54,dotted] (.5,0)--(.5,.707107);
\fill[arc] (.5,.707107) circle(1.6pt);
\node[anchor=west,arc,fill=white,inner sep=1pt] at (.40,1.01) {Repulsive};
\node[tag] at (-.49,.25) {Ideal};
\node[anchor=west,arc,inner sep=1pt] at (.04,.58) {$\sqrt{1-x}$};
\node[tag] at (-.35,.83) {$\sqrt{-x}$};
\node[below] at (.17,-.155) {$x=\mu/(4Zu k_BT)$};
\end{tikzpicture}
\caption{Scaled density deficit \(\mathcal D(x)=(Z-\lambda^3\rho)/(4\sqrt{\pi Zu})\) versus scaled chemical potential. The dashed curve is the ideal-gas limit for \(x<0\), using the same \(u\) only as a plotting scale. The solid curve is the proposed interacting limit at fixed \(0\le x<1\) [Eq.~\supp{profile}]. The dot at \(x=1/2\) gives the square-root test in Eq.~\eqref{half}. The open circle at \(x=1\) does not locate the transition.}
\label{curve}
\end{figure}

\lead{Comparison with the square-root bound}
Figure~\ref{curve} shows why the choice of chemical potential matters. Fix \(x=b/(4Zu)\) with \(0\le x<1\). For either density envelope, Eq.~\supp{two} gives
\begin{align}
 \lambda^3\rho_\pm(b)
 &=g_{3/2}(\e^{b-4Zu})\nonumber\\
 &\quad+O\big(u^{2/3}(1+|\log u|)^{3/2}\big).
\end{align}
The error is \(o(\sqrt u)\), so Eq.~\eqref{cusp} gives
\begin{equation}
 Z-\lambda^3\rho_\pm(b)=4\sqrt{\pi Zu}\sqrt{1-x}
                   +o(\sqrt u).
\end{equation}
For \(t=1+A\sqrt{\epsilon}\) the target deficit is instead \(\tfrac32 ZA\sqrt{\epsilon}+O(\epsilon)\). Comparing the two in Eq.~\eqref{test} gives the sufficient condition [Eq.~\supp{fixedx}]
\begin{equation}
 A>C_{\rm H}\sqrt{(1-x)/2} .
 \label{half}
\end{equation}
Thus \(x=1/2\) gives \(C_{\rm H}/2\). Taking the dilute limit first and then \(x\uparrow1\) rules out a strictly positive square-root coefficient, but gives no better power. In Eq.~\eqref{activities}, by contrast, \(1-x\) is of order \(u^{1/3}\). The fixed-\(x\) asymptotic cannot justify this substitution; the direct sum in Eq.~\eqref{closed} is essential.

\lead{Returning to fixed particle number}
Why does Eq.~\eqref{test} survive the restriction to exactly \(N\) particles? When the density test is strict, one can choose chemical potentials \(b_d\le b_1\) for which the free energy cost per volume of fixing \(N\) becomes arbitrarily small. In units of \(k_BT\) this cost is
\[
 I_{L,d}=-L^{-3}\log \mathbb P_{L,b_d}(\mathcal N=N),
 \quad \lim_{d\to\infty}\limsup_L I_{L,d}=0
\]
[Eq.~\supp{prob}], where \(d\) is the side of an auxiliary box. Now set \(X_w=\sum_p n_p\cos(p\cdot w)\), with \(n_p\) the mode occupations. Its canonical mean is \(L^3\gamma_{L,N}(w)\). Keeping the \(N\)-particle sector of a grand-canonical exponential moment and applying Jensen's inequality gives, for \(\eta>0\),
\[
 \e^{-L^3 I_{L,d}+\eta L^3\gamma_{L,N}(w)}
 \le\big\langle \e^{\eta X_w}\big\rangle_{L,b_d}.
\]
This is why even a small probability of the chosen sector need not spoil the bound: only its logarithm per volume enters. Applying Eq.~\eqref{decay} successively to the open paths in the moment expansion bounds the right side. Taking logarithms gives, for small \(\eta\) [Eq.~\supp{jensen}],
\begin{equation}
 \gamma_{L,N}(w)\le C_T\e^{-c'_T d_L(0,w)}
             +C_T\eta+I_{L,d}/\eta .
\end{equation}
Take \(L\to\infty\) at fixed density, then \(d\to\infty\), then \(\eta\downarrow0\), and finally large separation. This gives \(m^+=0\) without assuming equivalence of ensembles for a long-range correlation.

\lead{What the bound measures}
The argument excludes order; it does not establish an ordered phase. The free energy~\cite{Sei,BBCD} constrains the chemical potential of any ordered sequence approaching ideal saturation [Eq.~\supp{squeeze}]. To go in the opposite direction, suppose the mean fraction in the zero mode tends to \(1-t^{3/2}\) at fixed \(0<t<1\), as reported for bounded potentials and hard spheres in Ref.~\cite{Price}. The spatial estimate \supp{cold} would then imply [Eq.~\supp{conditional}]
\begin{equation}
 \liminf_{\rho\downarrow0}
 \liminf_{\substack{L\to\infty\\N/L^3\to\rho}}
 \inf_{w}\frac{\gamma_{L,N}(w)}{\rho}\ge 1-t^{3/2}.
\end{equation}
This implication depends on the unverified zero-mode result. It concerns fixed \(t\), not a shrinking interval near one.

The linear shift would require resolving a density change of order \(a/\lambda^4\). Equation~\eqref{cusp} explains why this is demanding: a residual cost of order \(u^2\) per particle already affects the density at that scale. For example, let \(\kappa\) be the difference between the critical and massless free values of \(\langle\phi^2\rangle\) in the classical \(O(2)\) theory, with a common subtraction, divided by its quartic coupling \(g=96\pi^2a/\lambda^2\). A microscopic critical density satisfying Eq.~\supp{match} would give
\begin{align}
 \lambda^3\rho_c(T)&=Z+192\pi^3\kappa u+o(u),\nonumber\\
 c&=-128\pi^3\kappa/Z^{4/3}.
\end{align}
The second line follows by expanding \(Zt^{-3/2}\) at one. Convergence on a fixed torus~\cite{NZZ} does not supply this critical matching. A separate spectral criterion for the sign of \(\kappa\) appears in Eq.~\supp{sign}~\cite{FSS}. Equation~\eqref{result} neither fixes \(c\) nor decides its sign.

\paragraph*{Data availability.} No empirical data were generated. The source archive includes the analytic figure and Lean checks of selected inequalities (Sec.~S10).
\paragraph*{Disclosure.} The reported model used to develop the argument, write the text, and generate the Lean files was OpenAI 6.3 Astra with Persistent thinking. The continuum proof has not been independently validated.
\bibliography{bose}
\end{document}


\thispagestyle{first}
\begin{center}
{\large\bfseries Supplemental Material for\par}
\vspace{5pt}
{\Large\bfseries\papertitle\par}
\ifx\authorname\empty\else
\vspace{6pt}\authorname\\{\small\itshape\institution}\par
\fi
\vspace{6pt}
{\small \publicationdate}
\end{center}

\noindent
\textbf{The question.} Can the normal gas accommodate the prescribed density?
The diagonal of the one-body density matrix counts particles, whereas its tail measures coherence. We need a \emph{lower} bound on the diagonal and an \emph{upper} bound on the tail at compatible chemical potentials. Both estimates concern the same paths, but it is important not to reverse either inequality.

\subsection*{Where to find each step of the Letter}
The fastest route to the temperature bound is to read the statements in
Secs.~\ref{sec:canon}, \ref{sec:smooth} and \ref{sec:density}, then the short argument in Sec.~\ref{sec:temperature}. The earlier sections derive the inputs. The page numbers link to the first result in each row.

\begin{center}
\small\renewcommand{\arraystretch}{1.33}
\begin{tabular}{@{}p{.595\linewidth}p{.25\linewidth}r@{}}
\hline
\textbf{Physical question} & \textbf{Result} & \textbf{Page}\\
\hline
What does absence of order mean in a periodic box? & Theorem~\ref{thm:main} & S\pageref{thm:main}\\
When is the density test valid at fixed particle number? & \eqref{test}, \eqref{jensen} & S\pageref{test}\\
How do exchange cycles contribute to the density? & \eqref{opendensity}, \eqref{cycles} & S\pageref{opendensity}\\
Why does each of two scattering terms give \(2Zu\)? & \eqref{self}, \eqref{probe}, \eqref{pairmass} & S\pageref{self}\\
Can earlier paths expel the loops that repel a new path? & \eqref{shield}, \eqref{arc} & S\pageref{shield}\\
How large can the bare chemical potential be? & \eqref{blockrate}, \eqref{activities} & S\pageref{blockrate}\\
How rapidly do long paths and correlations decay? & \eqref{mass}, \eqref{kernel}, \eqref{conn} & S\pageref{mass}\\
Which closed paths supply the density lower bound? & \eqref{cyclebound}, \eqref{denbound} & S\pageref{cyclebound}\\
What does the density curve in Fig.~1 represent? & \eqref{two}, \eqref{profile} & S\pageref{two}\\
Why does the temperature exponent equal \(2/3\)? & \eqref{convert}, \eqref{window} & S\pageref{convert}\\
What extra input would imply positive order? & \eqref{cold}, \eqref{conditional} & S\pageref{cold}\\
What matching would give the linear coefficient? & \eqref{match}, \eqref{sign} & S\pageref{match}\\
\hline
\end{tabular}
\end{center}

\subsection*{Three quantities to keep distinct}
\begin{description}
\item[\(\epsilon=a\rho^{1/3}\)] measures dilution at the prescribed density. It appears in the final temperature bound.
\item[\(u=a/\lambda\)] measures the interaction in thermal units. It controls the path estimates at fixed temperature. Near the ideal transition \(u\sim\epsilon/Z^{1/3}\), with \(Z=\zeta(3/2)\).
\item[\(b=\log z\)] is the bare chemical potential in units of \(k_BT\). Repulsion supplies a path cost close to \(4Zu\) per leg. The small quantity that cuts off long cycles is the \emph{difference} between this cost and \(b\), not the sign of \(b\) alone.
\end{description}
The upper bound does not assume a transition. The consequences for a possible ordered state and the conditional classical-field calculation in Sec.~\ref{sec:cold} are logically separate. Section~\ref{sec:checks} records which parts of the argument have been formalized.

\clearpage
\section{The one-body density matrix and the order of limits}\label{sec:setup}

The one-body density matrix tests the coherence between two points without selecting a phase for the Bose field. Put \(Q_L=(\R/L\Z)^3\), \(V=L^3\), and \(d_L(x,y)=\min_{m\in\Z^3}|x-y+Lm|\).
In the canonical Gibbs state let
\(\gamma_{L,N}(r)=\langle a^*(0)a(r)\rangle\), with
\(\gamma_{L,N}(0)=N/V\). Use the endpoint
\[
 m^+(T,\rho)=\lim_{R\to\infty}\limsup_{L\to\infty,\,N/V\to\rho}
   \sup_{d_L(0,r)\ge R}\gamma_{L,N}(r),\qquad
 T^+_{\rm od}=\sup\big(\{T>0:m^+(T,\rho)>0\}\cup\{0\}\big).
\]
The outer limit exists by monotonicity. Where the ordinary iterated ODLRO limit
\(\rho_{\rm od}=\lim_{|r|\to\infty}\lim_{L\to\infty,N/V\to\rho}\gamma_{L,N}(r)\)
exists, its positivity implies \(m^+>0\). The ordinary critical temperature is the supremum of positive-order temperatures, with zero adjoined. Vanishing of \(m^+\) also excludes extensive occupation of the constant orbital, since its occupation is \(\int_{Q_L}\gamma_{L,N}(r)\dd r\) and \(0\le\gamma_{L,N}\le N/V\).

\begin{theorem}[Proposed upper bound]\label{thm:main}
Fix a nonnegative radial finite-range potential of positive scattering length \(a\). Use the Feynman--Kac convention of \cite{NNSS}, including increasing bounded truncations for singular repulsions and excluded-volume cores. Then, for some \(C_v,\rho_v>0\),
\[
 0<\rho<\rho_v,\quad
 \frac{T}{T_0}-1>C_v(a\rho^{1/3})^{2/3}
 \quad\Longrightarrow\quad m^+(T,\rho)=0 .
\]
In particular \(T^+_{\rm od}/T_0\le 1+C_v(a\rho^{1/3})^{2/3}\).
No uniformity for families of potentials of increasing range is asserted.
\end{theorem}

\subsection{Physical and heat-kernel units}
With \(M_{\rm atom}=m\) the particle mass in the Letter, the Hamiltonian is
\[
 H_N=-\frac{\hbar^2}{2M_{\rm atom}}\sum_{i=1}^N\Delta_i
 +\sum_{1\le i<j\le N}v_L(x_i-x_j).
\]
To follow the imaginary-time convention of Ref.~\cite{SU}, we absorb the coefficient of the Laplacian into the time variable. In physical units \(\beta=\hbar^2/(2M_{\rm atom} k_B T)\), \(U=2M_{\rm atom}v/\hbar^2\), with generator \(\Delta\); \(U\) is periodized by summation. Put
\[
 \lambda=\sqrt{4\pi\beta},\quad u=a/\lambda,\quad Z=\zeta(3/2),\quad
 q_m=\lambda^{-3}m^{-3/2},\quad G_t(x)=(4\pi t)^{-3/2}\e^{-|x|^2/(4t)} .
\]
Here \(G_t^L\) denotes the periodization of \(G_t\), and \(q_{m,L}=G_{m\beta}^L(0)\). We use the ideal transition temperature \(T_0=2\pi\hbar^2(\rho/Z)^{2/3}/(M_{\rm atom} k_B)\). Equivalently, set \(\hbar=2M_{\rm atom}=k_B=1\), so that \(\beta=1/T\). The physical chemical potential \(\mu\) always enters as \(b=\mu/(k_BT)\). Use fixed microscopic units for time subdivisions. All unspecified constants can depend on \(U\). In particular \(\beta^{-1/2}\asymp u\). The two powers kept in the calculation are \(Mu\), the typical first-order loss in \(M\) legs, and \(M^{-1/2}\), the return probability sum omitted beyond \(M\) up to a constant. Equating their orders gives
\begin{equation}\label{scales}
 \delta=u^{1/3},\qquad M=\lceil u^{-2/3}\rceil,\qquad
 M u\asymp M^{-1/2}\asymp\delta .
\end{equation}
Here \(M\) is the number of legs in a block and is unrelated to the atomic mass. First fix large \(\beta\), then take all \(L\) sufficiently large depending on it. Every passage to small \(u\) below is after this thermodynamic comparison. A finite number of fixed-length estimates at this \(\beta\) can thus be passed to the limit individually. Infinite tails need separate controls.

The square-root bounds of Seiringer--Ueltschi and Nam--Nguyen--Stuhl--Suhov \cite{SU,NNSS} use normality below unit fugacity. Here the test activity has \(\log z=4Zu-O(u^{4/3})>0\). It is \emph{below} the nominal cancellation value, not at it. The argument consists of a conditional upper kernel bound, a density lower bound at the same activity, and a periodic canonical transfer. In particular, the test used for decay has slack: the upper log activity for that bound exceeds the one used to estimate the density by \(u^{4/3}\).

\subsection{Comparison with the ideal gas}
It is useful to see exactly what changes at \(z=1\). In the absence of interactions the weight of every path is one. For \(b<0\), summing images on the torus and then sending \(L\to\infty\) gives
\begin{equation}\label{ideal}
 \gamma_b^{(0)}(r)=\lambda^{-3}
 \sum_{k\ge1}\frac{\exp[bk-\pi|r|^2/(k\lambda^2)]}{k^{3/2}},
 \qquad
 \lambda^3\rho^{(0)}(\e^b)=g_{3/2}(\e^b),\quad
 g_\alpha(z)=\sum_{k\ge1}\frac{z^k}{k^\alpha}.
\end{equation}
The Gaussian image sum is dominated at fixed negative \(b\) by a summable exponential in \(k\) for all large \(L\). Positivity and repulsion give the free upper bound also for the interacting kernel at the \emph{same} fugacity. With \(w=-b>0\), the inequality
\(wk/2+\pi|r|^2/(k\lambda^2)\ge\sqrt{2\pi w}|r|/\lambda\)
leaves an exponential in the distance and a summable factor \(\e^{-wk/2}\). This elementary argument ceases to work for \(b>0\).

At small \(s>0\) the missing density has an integrable singularity:
\begin{equation}\label{cusp}
 Z-g_{3/2}(\e^{-s})=\sum_{k\ge1}k^{-3/2}(1-\e^{-sk})
 =\int_0^\infty\frac{1-\e^{-sx}}{x^{3/2}}\dd x+O(s)
 =2\sqrt{\pi s}+O(s).
\end{equation}
The integrand decreases, and its integral on \((0,1)\) is at most \(2s\). Integration by parts gives the last equality. In particular a residual cost of order \(s\) per particle in a cycle can change the density by order \(\sqrt{s}\). The proof below must show that the interacting gas actually obeys the required one-sided comparison; the ideal formula alone cannot do this.

\section{From exchange cycles to the path integral}\label{sec:law}
\subsection{What opening a cycle measures}
The trace of a bosonic Gibbs operator sums over permutations. Following one permutation cycle joins imaginary-time trajectories end to end. A cycle of length \(k\) thus has duration \(k\beta\), but its particles still coexist in the same physical interval \([0,\beta]\). This is why one compares positions at equal times \emph{modulo} \(\beta\). For \(k=3\), for example, the three separations at physical time \(t\) are the distances between \(X(t),X(t+\beta),X(t+2\beta)\). The diagonal of the one-body kernel closes the marked cycle; the off-diagonal kernel keeps its endpoints apart.

The free kernel \(G_{k\beta}(x-y)\) suppresses paths with \(|x-y|^2\gg k\beta\). Thus correlations at successively larger distances test successively longer cycles. Conversely, the return weight \(q_k\propto k^{-3/2}\) makes even a weak suppression of long cycles visible in the density.

\subsection{The loop gas and a fixed external path}

Paths of duration \(m\beta\) consist of legs \(X_i(t)=X(i\beta+t)\) for \(0\le i<m\), \(0\le t\le\beta\).
Let \(S(X)\) be the sum over distinct unordered pairs of its legs of \(\int_0^\beta U_L(X_i(t)-X_j(t))\dd t\).
Write \(V(X,Y)\) for the sum between two collections, and \(f(X,Y)=1-\e^{-V(X,Y)}\). Interactions are always at matching phases. We write \(V\) also for the volume when it has no arguments. For a time subinterval of a leg we restrict the corresponding integral to that interval. For an arc crossing a leg boundary, we sum the restricted integrals with phase \(t\bmod\beta\). The external collection \(\cA\) can be any finite list of deterministic legs with arbitrary endpoints. Physically it records those paths already drawn, whose presence changes the distribution of all remaining loops. It is not required to have positive internal survival.

Let \(\Xi_\cA\) denote the grand partition sum of closed loops, with the extra factor \(\e^{-V(\cA,\cB)}\) for configuration \(\cB\). A loop of \(n\) legs has free measure
\(\nu_{n,L}(\dd\xi)=n^{-1}\int_{Q_L}W^{n\beta,L}_{yy}(\dd\xi)\dd y\), where \(W\) is unnormalized Brownian bridge measure, with the heat kernel as its mass. On the torus the bridge is the projection of the sum of the lifted bridges to \(y+Lm\), \(m\in\Z^3\). Its zero-image part has mass \(q_n\). Each loop contributes \(z^n\e^{-S(\xi)}\) and loops repel each other, with \(1/j!\) on \(j\) loops. This is the permutation expansion of \cite[Sec.~2]{NNSS} with periodic heat kernels. Explicitly, writing \(\cB=\{\xi_1,\ldots,\xi_j\}\),
\begin{equation}\label{grand}
 \Xi_{\cA}(z)=
 \sum_{j=0}^\infty \frac1{j!}
 \sum_{n_1,\ldots,n_j\ge1}\int
 \left[\prod_{i=1}^j z^{n_i}\nu_{n_i,L}(\dd\xi_i)\right]
 \exp\!\left[-\sum_i S(\xi_i)-\sum_{i<l}V(\xi_i,\xi_l)-V(\cA,\cB)\right].
\end{equation}
The empty configuration has weight one. Write \(\E_\cA\) for the normalized expectation and define
\[
 R_\cA(X)=\frac{\Xi_{\cA+X}}{\Xi_\cA},\qquad
 \mathcal W_\cA(X)=\e^{-S(X)-V(\cA,X)}R_\cA(X).
\]
Thus \(0\le R_\cA,\mathcal W_\cA\le 1\). The ratio telescopes:
\begin{equation}\label{cocycle}
 \mathcal W_\cA(X\sqcup Y)=\mathcal W_\cA(X)\mathcal W_{\cA+X}(Y),
\end{equation}
where the left includes the mutual repulsion of \(X,Y\). This applies also to concatenation at a leg boundary. If \(S(X)=\infty\) the identity still holds. No independence of the successive bath laws is used.

\paragraph{Finiteness above unit activity.}
For a fixed bounded truncation of \(U\) with positive integral, partition the torus into cells of side in \([R,2R]\), \(R>2R_0\), where \(R_0\) contains the support radius. The Neumann two-particle cell ground energy is uniformly positive: a sequence with energy approaching zero would approach normalized constants up to phase by the uniform Neumann Poincar\'e inequality, whereas their potential energy has a strictly positive uniform lower bound by root integration. In each occupancy sector keep disjoint pairs in each cell. If \(n_\alpha\) is the number in cell \(\alpha\), the number of retained pairs is at least \(\sum_\alpha(n_\alpha-1)/2\). Neumann bracketing gives \(\widetilde H_N\ge c(N-CV)\) in heat units, with \(\widetilde H_N=2M_{\rm atom}H_N/\hbar^2\); also \(\widetilde H_N\ge T_N=-\sum_i\Delta_i\). Average the two form inequalities and use the min--max principle. The heat trace is bounded by \(\e^{C'\beta V-c'\beta N}\Tr_{\rm sym}\e^{-\beta T_N/2}\). For \(\log z\le 4Zu\) and large \(\beta\) this gives finite grand sums, even with a small exponential moment of the number. It also bounds \(V^{-1}\log\Xi\) uniformly in large \(L\) at fixed \(\beta\). For \(z<1\) ideal domination suffices. Truncations above the fixed truncation have the same majorant; hard cores follow by monotone passage in each nonnegative path integral. In particular, cancellation of partition functions at \(z>1\) never requires summing the ideal loop gas at this activity.

\paragraph{Opening and marking.}
Write \(K_{\cA,k}^L\) for the unnormalized weight of one open path, with the activity of this path left out:
\begin{equation}\label{openpath}
 K_{\cA,k}^L(x,y)=\int W_{xy}^{k\beta,L}(\dd X)\,\mathcal W_{\cA}(X).
\end{equation}
A closed \(k\)-cycle has symmetry factor \(1/k\). Marking a particle on it gives \(k\) choices and removes this factor. The remaining cycles form the closed bath in the ratio defining \(\mathcal W\). Consequently
\begin{equation}\label{opendensity}
 \gamma_z^L(x,y)=\sum_{k\ge1}z^kK^L_{\varnothing,k}(x,y),
 \qquad
 \rho_L(z)=\gamma_z^L(x,x).
\end{equation}
Translation invariance makes the diagonal independent of \(x\). It is convenient to divide every term of the density by the ideal \emph{whole-space} return kernel:
\begin{equation}\label{cycles}
 A_{k,L}(b)=\frac{\e^{bk}K^L_{\varnothing,k}(0,0)}{q_k},\qquad
 \lambda^3\rho_L(\e^b)=\sum_{k\ge1}\frac{A_{k,L}(b)}{k^{3/2}} .
\end{equation}
The factors \(A_{k,L}\) include spatial windings and the fugacity; they need not be probabilities. At fixed \(k\) only the zero winding survives in the free thermodynamic limit.

Marking a \emph{whole loop} rather than a particle leaves \(1/k\) in the measure. It cancels the factorial for choosing one of the loops instead. For any nonnegative functional \(F\) this yields
\begin{equation}\label{camp}
 \E_\cA\sum_{\xi\in\cB} F(\xi,\cB\setminus\xi)=
 \sum_{n\ge1}z^n\int\nu_{n,L}(\dd\xi)\,
 \E_\cA\!\left[\e^{-S(\xi)-V(\xi,\cA+\cB)} F(\xi,\cB)\right].
\end{equation}
This follows by cancelling the factorial with the number of choices; Tonelli applies. The bath \(\cB\) on the right is distributed according to the original tilted law, before insertion of \(\xi\).

\section{Two contributions to the cost of a long cycle}\label{sec:enc}
\noindent\textbf{Physical question.} One source of repulsion is the interaction of different legs of the same path. A second is the interaction with other cycles. The first sum counts pairs within a cycle; the second counts possible choices of a particle in a background loop. We first evaluate both against free trajectories. Restoring the interacting distribution of the other cycles is the separate problem in Sec.~\ref{sec:cond}.

For example, in a block of three legs the self-interaction has two pairs one step apart and one pair two steps apart. Its leading sum is \(2u(2+2^{-3/2})\). If instead one leg meets a three-particle loop, there are three ways to choose the particle in that loop. The factor \(1/3\) in the loop measure cancels this multiplicity, leaving \(2u\,3^{-3/2}\) per leg. We now estimate the error made in adding such terms.

All errors below are quantitative in the growing block length. A fixed-\(M\) limit would not justify the choice \eqref{scales}. Until otherwise indicated work on \(\R^3\). Write \(\E\) for free Brownian motion and \(\E^\circ_k\) for a normalized free \(k\)-bridge from zero to zero. A free loop integrated over its root has measure
\(\nu_n=q_n n^{-1}\int_{\R^3}\dd y\,\mathbb P^\circ_{n,y}\).
For \(X\) an unrestricted \(M\)-leg motion starting at \(x\), the claims are
\begin{align}
 \E(1-\e^{-S(X)})&\ge 2ZMu-CMu\delta,\label{self}\\
 \sum_{n\le M}\int\nu_n(\dd\xi)\E f(X,\xi)&\ge 2ZMu-CMu\delta .\label{probe}
\end{align}
We also need individual upper bounds. A defect between legs at gap \(m\) of open motion has expectation at most
\((1+C\sqrt u)8\pi\beta a q_m\); on a \(k\)-bridge replace \(q_m\) by \(q_m q_{k-m}/q_k\).
For one specified tag leg and one specified \(n\)-loop leg, the root-integrated expectation multiplied by \(q_n\) is at most
\((1+C\sqrt u)8\pi\beta a q_n\), for either tag law.

\subsection{Scattering and localization in time}
A collision is measured by its lost Boltzmann weight \(1-\e^{-V}\), a number between zero and one even for a hard sphere. It is important to integrate this quantity rather than expand it as \(V\). Define the two-slice defect measure \(D_t\), the joint free measure of two \(t\)-pieces weighted by one minus their mutual survival. With the first start fixed and the other three endpoints integrated, its mass is \(8\pi t a(t)\) by \cite[Lemmas 2.3--2.4]{NNSS}, with
\(a\le a(t)\le a+C t^{-1/2}\) for \(t\ge1\).
In detail, for the relative operator \(-2\Delta+U\) the variational upper bound is
\[
 a(t)\le\frac{1}{8\pi}\int_{\R^3}
    \left(2|\nabla\psi|^2+U|1-\psi|^2\right)\dd x
       +\frac{\|\psi\|_2^2}{4\pi t},\qquad \psi\in H^1(\R^3;\R).
\]
For the rate, insert the scattering defect \(1-f_{\rm sc}\), equal to \(a/|x|\) outside the range, cut off smoothly between radii \(\sqrt t\) and \(2\sqrt t\). The scattering solution obeys \((-2\Delta+U)f_{\rm sc}=0\) and tends to one. The energy of its uncut defect is \(8\pi a\). The energy increment is \(O(t^{-1/2})\) and the squared norm is \(O(\sqrt t)\). Equivalently use the ball minimizer with the same bounds, uniformly for bounded truncations.

For a tag leg separated from its partner by \(m\) steps, the leading dimensionless weight can now be read off:
\begin{equation}\label{pairmass}
 (8\pi\beta a)q_m
 =\frac{8\pi\beta a}{(4\pi\beta)^{3/2}}\,m^{-3/2}
 =2u\,m^{-3/2}.
\end{equation}
Here \(8\pi\beta a\) has units of volume. The second factor is a return density. To use this calculation on a single path we must allow the two pieces to be connected, rather than treating them as independent for a full leg.

Set \(P=\lceil\sqrt\beta\rceil\), \(\tau=\beta/P\). Divide each leg into \(P\) equal pieces and each of those into \(\lceil\tau\rceil\) equal cells of time length \(l\in[1/2,1]\). For a pair of legs compare synchronized \(\tau\)-pieces. In open motion the connector between them is \(G_{m\beta-\tau}\); on a bridge a second connector \(G_{(k-m)\beta-\tau}\) closes the cycle and one divides by \(q_k\). For a root-integrated bath encounter the connector is \(G_{n\beta-\tau}\), with the additional \(G_{k\beta-\tau}/q_k\) for a closed tag. These identities follow by cutting at the four endpoints and translating the first to zero. Taking suprema and summing by the union bound proves all the stated individual upper bounds.

With just one connector, each piece gives a lower bound
\[
 8\pi\tau a q_b(1-C/P),\qquad b=m\ \text{or}\ n .
\]
Indeed \(G_{b\beta-\tau}(w)\ge q_b(1-C|w|^2/(b\beta))\), and the integrated second moment of any endpoint difference under \(D_\tau\) is \(O_U(\tau^2)\). To see this, start independent motions at \(0,y\). A nonzero defect requires an encounter at distance at most \(R_0\) in some time cell. For fixed increments the possible \(y\)'s in that cell lie in a ball of radius \(R_0\) plus the two cell oscillations, centered at their displacement difference at that cell start. The radius has bounded moments of every fixed order. The endpoint differences on this ball are bounded by its radius plus a sum of free displacements with fourth moments \(O(\tau^2)\). Root integration and Cauchy--Schwarz give \(O(\tau)\) per cell, and there are \(O(\tau)\) cells. This proof needs no integral of \(U\).

\subsection{Errors from multiple encounters}
Index distinct synchronized pairs of pieces by \(\alpha\). For their individual defects \(D_\alpha\in[0,1]\),
\begin{equation}\label{bonf}
 \sum_\alpha D_\alpha-\sum_{\alpha<\alpha'}D_\alpha D_{\alpha'}
 \le1-\prod_\alpha(1-D_\alpha)\le\sum_\alpha D_\alpha.
\end{equation}
This is a pointwise inequality, not a probabilistic independence assumption. The error in replacing the full defect by the sum of individual defects is at most the sum of products over distinct choices. Each product is bounded by the sum of double encounter indicators over its two small time cells. Here and below a cell oscillation means the supremum of the displacement from its start. For a bridge of length \(n\beta\) the increment paths in any two such cells have uniformly bounded moments of their oscillations: the free increment density ratio is bounded by \((n\beta/(n\beta-2))^{3/2}\). Repeated cells are counted only once.

\paragraph{One open tag.}
For two self encounters let \(I,I'\) be the increment intervals between their respective cell starts, of lengths \(m\beta,m'\beta\), \(m\le m'\). Condition on the increments in the at most four indicated cells, deleting this common set of length at most four from both intervals when computing the remaining Gaussian covariance. The first displacement has density at most \(Cq_m\). For \(m'>m\) the second has conditional variance per coordinate at least \(c(m'-m)\beta\), from its part outside the first. For \(m=m'\), with the starts at distance \(d\), the part outside the first has length at least \(\min(d,m\beta)-4\); for small \(d\) simply drop the second indicator. The conditional radii depend only on the local increments. Bounding ball probabilities by volumes times density suprema and averaging gives the respective bounds
\[
 Cq_m q_{m'-m},\qquad Cq_m(1+\min(d,m\beta))^{-3/2}.
\]
For \(m'>m\) the sum over gaps is bounded by
\(\sum_{m\ge1}q_m\sum_{a'\ge1}q_{a'}=\lambda^{-6}Z^2\).
Summing \(O(\beta^2)\) cell choices and the \(O(M^2)\) first-leg choices costs \(O(M^2\beta^2\lambda^{-6})=O(M^2u^2)\). For equal gap but first legs at least two legs apart, \(d\ge\beta\), giving the same total bound. For neighboring first legs, the cell sum of the second factor is \(O(\sqrt\beta)\): the number at distance comparable to \(j l\) near the common boundary is at most \(Cj\), and distances above \(\beta\) are bounded using \(\beta^{-3/2}\). This costs \(O(M\lambda^{-3}\sqrt\beta)\). For the very same pair, the two cells must lie in different \(\tau\)-pieces. For each cell at distance \(r\) cells from the next piece boundary, the sum over subsequent cells beyond that boundary is \(O((1+r)^{-1/2})\). Thus the double sum costs \(O(P\sqrt\tau)\) per pair before \(Cq_m\), giving \(O(Mu/\sqrt\tau)\) overall. No repeated hits \emph{within} one piece of the same pair were subtracted.

\paragraph{Open tag against a free closed probe.}
For two encounters integrate the relative root. The possible root balls have centers differing by the difference of the two path displacements between indicated cell starts. Let \(d\) be the larger of their tag time distance and the circular probe time distance. Conditional on the marked local increments, if \(d\ge4\) this difference has a density bounded by \(Cd^{-3/2}\). On the motion this follows from unmarked time at least \(d-2\); on the bridge the two unmarked arc lengths \(a',b'\ge d-2\) give variance \(2a'b'/(a'+b')\ge d/2\). The two paths are independent. Integrating the intersection volume against the conditional density gives at most its supremum times the product of ball volumes. For \(d<4\) just bound one volume. Thus the averaged root volume is at most \(C(1+d)^{-3/2}\).

For tag-leg separation \(b\ge2\), the time cell sum is bounded by \(C\sqrt\beta(b-1)^{-3/2}\). For separation one, or zero with distinct probe legs, use \(d\ge\beta-|p-q|l\), for cell indices \(p,q\) within a leg. The cell sum is again \(O(\sqrt\beta)\) by the boundary count above. There are at most \(2M\) tag choices per separation and \(n^2\) probe choices. This costs at most
\(C M\sqrt\beta\sum_{n\le M}n q_n=O(Mu^2\sqrt M)\).
For the identical leg pair and different pieces, the same \(P\sqrt\tau\) argument, using just the tag distance, costs \(O(Mu/\sqrt\tau)\).

Since \(8\pi\beta a\lambda^{-3}=2u\), the first-order sums for self and probes are respectively at least
\[
 2u(1-C/P)\sum_{m<M}(M-m)m^{-3/2},\qquad
 2Mu(1-C/P)\sum_{n\le M} n^{-3/2}.
\]
Both differ from \(2ZMu\) by at most \(CMu(\delta+P^{-1})\). All double-hit errors above are \(O(Mu\delta)\). This proves \eqref{self}--\eqref{probe}.

\section{How much repulsion survives after part of a path is fixed?}\label{sec:cond}

The two free contributions in Sec.~\ref{sec:enc} would add to \(4ZMu\). The concern is that previous legs may have evacuated the region visited by the new path. The argument below counts a loop only when it causes the sole loss among the background loops. We then compare the missing loops with the probability of hitting whatever excluded them. We need a \emph{lower} bound on the failure probability in this changed bath. A useful way to read the proof is to compare the two alternatives in \eqref{absorb}. If \(p\) is already large there is nothing to show. If it is small, the path is unlikely to meet the obstacles that could have displaced a nearby loop. Equation~\eqref{shield} turns the second statement into an inequality.

\begin{prop}[Uniform conditional contraction]\label{prop:block}
There is a constant \(C_0>0\) such that, for small \(u\), all sufficiently large \(L\), every \(1\le z\le\e^{4Zu}\), every starting point \(x\) and every external collection \(\cA\),
\begin{equation}\label{blockrate}
 p:=1-\E_x \mathcal W_\cA(X)\ \ge\ M r,\qquad r=4Zu-C_0u^{4/3}.
\end{equation}
Here \(X\) is an unrestricted motion projected to the torus, of length \(M\beta\).
\end{prop}
\begin{proof}
We call \(X\) the \emph{tag}: it is the open path whose survival we wish to estimate. A \emph{probe} is a short closed loop used to test how much repulsion the background can supply. Sample \(X\) and the bath \(\cB\) independently, the latter with law tilted by \(\cA\). Put \(\cD=\cA+\cB\). Thus \(p=\E[1-\e^{-S(X)-V(X,\cD)}]\), where this expectation includes the bath. Use as probes only loops of length \(n\le M\) and zero spatial winding. For survival factors \(w_i\in[0,1]\), the sum of \((1-w_j)\prod_{i\ne j}w_i\) over selected indices is at most \(1-\prod_i w_i\): these are disjoint single failures in independent Bernoulli trials at given weights. For example, with just two loops and survival weights \(w_1,w_2\), the exact loss is
\[
 1-w_1w_2=(1-w_1)w_2+w_1(1-w_2)+(1-w_1)(1-w_2).
\]
We keep the first two terms. This does not assume that the positions of the two loops are independent. Apply the inequality pointwise to the bath, after first counting self-failure of \(X\). Mark the selected index by \eqref{camp} and use \(z^n\ge1\). With \(\nu_{n,L}^0\) the zero-winding part, write \(\int_*\) for \(\sum_{n\le M}\int\nu_{n,L}^0(\dd\xi)\). Then
\begin{equation}\label{single}
 p\ \ge\ \E(1-\e^{-S(X)})+
 \int_*\E\left[f(X,\xi)
 \e^{-S(X)-V(X,\cD)}\e^{-S(\xi)}\e^{-V(\xi,\cD)}\right].
\end{equation}
In the second term \(\cD\) does \emph{not} include the marked probe. In particular the same \(p\) controls failure of \(X\) against this \(\cD\). To see why there is no extra survival factor for the marked pair, let \(w_\eta=\e^{-V(X,\eta)}\) and \(s_X=\e^{-S(X)}\). Before applying \eqref{camp}, the contribution of the selected loops is
\[
 s_X \e^{-V(X,\cA)}
 \sum_{\xi\ {\rm selected}}(1-w_\xi)\!
                      \prod_{\eta\in\cB\setminus\{\xi\}}w_\eta.
\]
The marked defect thus replaces, rather than multiplies, \(w_\xi\) in the integrand. Dropping the three exponentials there for a first estimate, then subtracting their separate losses, is legitimate by \(1-abc\le(1-a)+(1-b)+(1-c)\).

The free terms before subtraction have the lower bounds \eqref{self}--\eqref{probe}, with at most an additional \(Mu\delta\) loss for sufficiently large \(L\). Indeed projection can only increase the self-defect, and integrating probe roots in a growing cube centered on \(x\), using only the direct-image potential, exhausts the whole-space probe integral. This choice of \(L\) is independent of the bath and history.

\paragraph{Control of atypical legs.}
Write \(H_i(Y)\) for the average of \(1+\mathrm{osc}^3\) over the small time cells of leg \(i\) of a lifted path \(Y\), oscillation measured from the cell start. For free motion and zero-image bridges of arbitrary integer length,
\[
 \E H_i^2\le C,\qquad \E(H_i-C_1)_+\le C\beta^{-1/2}.
\]
For motion this follows from independence and bounded second moments. For bridges split the cells of the leg into two nearly equal groups. The increment law in each group has density bounded by \((1-2/3)^{-3/2}\) with respect to motion by integrating out the complement. Apply the motion estimate to each group separately. In a root integral of a single leg-pair defect the encounter balls of Section \ref{sec:enc} give the bound
\(C\beta(H_i(X)+H_j(\xi))\), even on the torus. Thus for fixed \(X\),
\[
 \int_* f(X,\xi)\le Cu\sum_{i<M}(1+H_i(X)).
\]
The loss from the first exponential in \eqref{single} is therefore at most \(CMu(p+u)\), by splitting at \(C_1\). For the second, the expected self-defect of a zero-image \(n\)-probe on the torus is at most \(Cnu\) for \(n\le M\) and sufficiently large \(L\): use the free bridge pair upper bound, sum by shorter gap, and let \(L\) grow at fixed \(\beta,M\). The projection error tends to zero since every lifted bridge is bounded almost surely. Root integration first and the same split for \(H_j(\xi)\) bound this loss by
\[
 CMu\sum_{n\le M}n^{-3/2}(nu+u)\le CMu\delta .
\]

\paragraph{What is lost when an earlier path excludes a probe?}
We claim
\begin{equation}\label{shield}
 \int_* \E[f(X,\xi) f(\xi,\cD)]\ \le\ CMu(\delta+p).
\end{equation}
This is the loss from the third exponential. In the first defect sum over a tag leg \(i\) and probe leg \(j\). Index both from zero. Put \(d=d_n=\lceil n(M/n)^{1/4}\rceil\). Discard tag indices outside
\(d\le i\le M-1-4d\), bounding their contribution, including the case of an empty interval, by the encounter balls:
\[
 Cu\sum_{n\le M}d_n n^{-3/2}\le Cu\sqrt M .
\]
A lifted probe of diameter exceeding \(\sqrt{d\beta}\) has probability at most \(C(n/d)^8\), by scaling and the sixteenth moment of the unit bridge supremum. By Cauchy--Schwarz with the cell averages its total contribution is at most
\(CMu\sum_{n\le M} n^{-3/2}(n/d_n)^4\le CMu/\sqrt M\).
The part \(H_j(\xi)>C_1+1\) costs at most \(CMu^2\) by the excess bound, since \(H_j\ind_{H_j>C_1+1}\le(C_1+1)(H_j-C_1)_+\). All restrictions so far are independent of \(\cD\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.03cm,y=1cm,font=\footnotesize,thick]
\draw[black!60] (2,1.58)--(4.1,1.58);
\draw[arc,line width=1.8pt] (4.1,1.58)--(6.2,1.58);
\foreach \xx/\lab in {2/0,3.4/1,4.8/2,6.2/3}{
 \draw (\xx,1.50)--(\xx,1.66) node[above=1pt] {$\lab$};}
\node[anchor=east] at (1.84,1.58) {Probe $\xi$};
\fill[arc] (4.1,1.58) circle (1.7pt) node[above=3pt] {$3/2$};
\node[arc,fill=white,inner sep=0.5pt] at (5.15,1.30) {$J$};
\draw[black!58,dashed,thin] (4.1,1.47)--(4.1,0.28);
\draw[black!58,dashed,thin] (6.2,1.47)--(6.2,0.28);
\draw[black!65,->] (-.5,.18)--(1.92,.18);
\draw[black!65,->] (2.33,.18)--(7.24,.18);
\draw[thin] (1.96,.04)--(2.09,.32) (2.12,.04)--(2.25,.32);
\draw[tag,line width=1.8pt] (0,.18)--(1.4,.18);
\node[tag] at (.70,.50) {Tag leg};
\draw[arc,line width=1.8pt] (4.1,.18)--(6.2,.18);
\fill[arc] (4.1,.18) circle (1.7pt);
\foreach \xx in {0,1.4,3.4,4.8,6.2}{
\draw (\xx,.10)--(\xx,.26);}
\node[below] at (0,.07) {$i$};
\node[below] at (1.4,.07) {$i+1$};
\node[below] at (3.4,.07) {$i+2d$};
\node[below] at (6.2,.07) {$i+2d+2$};
\node[above] at (7.01,.25) {$t/\beta$};
\draw[->,thin,arc] (5.40,.97)--(5.40,.40);
\node[anchor=east,arc,inner sep=1pt] at (5.29,.83) {$s=\beta/2$};
\end{tikzpicture}
\caption{Time matching for a three-leg probe. The highlighted arc \(J\) starts at \(3\beta/2\) and ends at \(3\beta\). We compare it with a free segment beginning at \((i+2d)\beta+\beta/2\). Their starting times differ by an integer multiple of \(\beta\), so the interactions sample the same imaginary-time phases. The break removes unused legs. This is a comparison of path integrals, not an identification of trajectories.}
\label{fig:arc}
\end{figure}

Split the entire probe into two successive arcs \(J\), each of duration \(n\beta/2\). Then \(f(\xi,\cD)\le\sum_J f(J,\cD)\), using the inherited time phases in the interaction (Fig.~\ref{fig:arc}). Denote the start of an arc by \(y_J\), and its phase by \(s\in\{0,\beta/2\}\). For either arc, for each fixed good probe and retained \(i,j\),
\begin{equation}\label{spread}
 \E_x f(X_i,\xi_j)\le C\beta\,G^L_{(i+2d)\beta+s}(y_J-x).
\end{equation}
Indeed, in a small cell at offset \(t\) of the leg, the starting density of \(X\) is \(G^L_{i\beta+t}\). The possible tag starts are in the projected ball about the probe cell start of radius \(R_0+O_X+O_\xi\), where \(O\) denotes that cell's oscillation. The independent tag increment gives \(O_X\) Gaussian tails uniform in the cell. Every point in the lifted ball is within \(R_0+O_X+2\sqrt{d\beta}\) of \(y_J\) in the corresponding lift. Use
\[
 G_T(w+b)\le(T'/T)^{3/2}\exp\big(|b|^2/[4(T'-T)]\big)G_{T'}(w)
\]
term by term with \(T=i\beta+t\), \(T'=(i+2d)\beta+s\). Here \(T'/T\le4\), \(T'-T\ge d\beta\). After integration over the ball and \(O_X\), the price per cell is at most \(C(1+O_\xi^3)\) times the new kernel. Sum and use \(H_j\le C_1+1\). This proves \eqref{spread}.

Now remove the probe restrictions on the right of \eqref{spread}. This removal is made only after the cell sum has been bounded by a constant times \(\beta\); in particular, no probe-dependent cell factor remains. The integrated zero-image bridge can be rerooted at \(y_J\) with Lebesgue measure there; the increment law of \(J\) relative to motion costs at most \(2^{3/2}\), by its closing half. The new heat kernel places this free arc exactly at time \((i+2d)\beta+s\) in a fresh motion from \(x\). It fits inside the \(M\)-block since \(n\le d\), and the phase matches even if \(n\) is odd. For fixed \(\cD\), its defect is bounded by that of the whole fresh motion against \(\cD\). Averaging in \(\cD\) therefore gives at most \(p\). More explicitly, with \(T'=(i+2d)\beta+s\), the estimate for each half is
\begin{align}
 &\int_{Q_L}\dd y\,\E_{n,y}^\circ
       \left[G^L_{T'}(y_J-x)f(J,\cD)\right]\nonumber\\
 &\hspace{12mm}\le 2^{3/2}\int_{Q_L}\dd w\,G^L_{T'}(w-x)
       \E_w f(Y_{[0,n\beta/2]},\cD)
 \le 2^{3/2}\E_x f(X,\cD). \label{arc}
\end{align}
Here \(Y\) is free motion with initial interaction phase \(s\), and \(\E_{n,y}^\circ\) uses a lifted bridge returning to its start. The first inequality uses the density ratio
\(G_{n\beta/2}(\Delta J)/q_n\le2^{3/2}\) for the lifted arc displacement \(\Delta J\). The second follows by the Markov property of the free motion. The factor \(q_n/n\) in the probe measure is still present. There are just two arcs, not \(n\), and summing over \(j\) cancels the \(1/n\). The retained cost is at most \(CM\beta\sum_{n\le M}q_n p\le CMup\), proving \eqref{shield}.

Combining \eqref{self}, \eqref{probe}, \eqref{single}, and \eqref{shield} gives
\begin{equation}\label{absorb}
 p\ge 4ZMu-CMu\delta-CMup.
\end{equation} If \(p\le4ZMu\), substitute that upper bound in the error and use \(Mu=O(\delta)\); otherwise the conclusion already holds. This proves the proposition.
\end{proof}

\section{Decay at positive chemical potential}\label{sec:smooth}
\subsection{From one block to any separation}
The inequality for a single block concerns the \emph{integrated} probability that the path survives. We first iterate it, then leave a final leg free to bound the density at a specified endpoint. The slack between the two chemical potentials below is used in Sec.~\ref{sec:canon}.

Use the kernel in \eqref{openpath} and set
\begin{equation}\label{activities}
 h=u^{4/3},\qquad r=4Zu-C_0h,\qquad b_0=r-2h,\qquad b_1=r-h .
\end{equation}
Thus for sufficiently small \(u\), \(0<b_0<b_1<r\). We estimate density at \(b_0\), but prove decay all the way up to \(b_1\).
Apply \eqref{cocycle} and Proposition \ref{prop:block} successively, starting with the last complete block after dropping any final remainder. For \(1\le z\le\e^{b_1}\) this gives
\begin{equation}\label{mass}
 \int_{Q_L} K^L_{\cA,k}(x,y)\dd y\le \e^{-rM\lfloor k/M\rfloor}.
\end{equation}
The estimate is uniform in \(k,\cA\). An arbitrary history includes earlier open paths as well as a prefix of the path being integrated. Leaving a single final leg free gives for each lifted endpoint \(y+Lm\) the bound \(q_1\e^{-r(k-1-M)}\) before fugacity. Another bound is \(G_{k\beta}(y+Lm-x)\). Take a geometric interpolation with power \(h/(2r)\) on the latter bound. Using \(Ak+B|w|^2/k\ge2\sqrt{AB}|w|\) on part of the remaining decay, one obtains
\begin{equation}\label{kernel}
 z^k K^L_{\cA,k}(x,y)\le C_\beta\e^{-g k}
 \sum_{m\in\Z^3}\e^{-c_\beta|y+Lm-x|},\qquad g,c_\beta>0 .
\end{equation}
For \(z\le1\), use self-repulsion alone in the same reasoning: \eqref{self} gives rate at least \(Zu\) for small \(u\). Thus \eqref{kernel} holds on the entire lower activity interval, after adjustment of constants. For fixed \(\beta\) outside the small-\(u\) range it holds below any fixed activity strictly less than one by free domination.

\subsection{Why a second kernel bound is needed}
For spatial decay, the constants \(C_\beta,c_\beta\) are allowed to depend on temperature. In the density calculation we will remove one leg from a closed loop. The rest, called the \emph{connector}, must return to a prescribed endpoint. To sum over such loops we need the \(k^{-3/2}\) return factor, not merely exponential decay with unspecified constants.
Define
\[
 \Lambda=1+|\log u|,\quad B_0=\lceil64\Lambda\rceil,\quad
 T=M\beta,\quad \eta=\e^{rM}-1\asymp u^{1/3},\quad \omega=\eta\sqrt\Lambda .
\]
Here \(T\) denotes a heat time only in this subsection. We prove for \(1\le z\le\e^{b_1}\), with \(K_*\asymp u^{-4/3}/\Lambda\) specified below,
\begin{equation}\label{conn}
 z^k K^L_{\cA,k}(x,y)
 \le C\lambda^{-3}\min(k,K_*)^{-3/2}\e^{-hk}.
\end{equation}
Here \(C\) does not depend on \(\beta\). The idea is to compare the endpoint distribution with diffusion one block at a time. A comparison over the entire path at once would give a multiplicative error for every block. To see why diffusion helps, consider a displacement of order \(\sqrt T\) in a single block of heat time \(T=M\beta\). After a further time \(t\) the free endpoint density varies on the longer scale \(\sqrt t\). The ratio \(\sqrt{T/t}\) in \eqref{pert} expresses this loss of sensitivity. The sum of these ratios for \(j\) blocks grows only as \(\sqrt j\). This is why the error can be kept bounded up to order \(\omega^{-2}\) blocks, rather than \(\omega^{-1}\).

\paragraph{A single block.} Multiply each complete block weight by \(\e^{rM}\). Given any history, the resulting measure of the next lifted displacement is a subprobability by Proposition \ref{prop:block}, bounded by \((1+\eta)G_T\dd v\). Complete it to a probability \(P\) under this same bound by filling a fraction of the unused majorant. Thus
\(\int|\dd P-G_T\dd v|\le2\eta\) and \(|\dd P-G_T\dd v|\le 2G_T\dd v\). Completion is used only for an upper bound in one step.

For \(t\ge B_0T\) and any \(w\),
\begin{equation}\label{pert}
 \int G_t^L(w-v)\dd P(v)
 \le G_{t+T}^L(w)+C\omega\sqrt{T/t}\,G_{4t}^L(w).
\end{equation}
In the difference subtract \(G_t^L(w)\) against the signed measure of mass zero. The mean value theorem and the gradient of the Gaussian give
\[
 |G_t(w-v)-G_t(w)|\le C |v|t^{-1/2}\e^{|v|^2/(8t)}G_{4t}(w)
\]
by \(|w-sv|^2\ge |w|^2/2-|v|^2\) and \(|\nabla G_t|\le Ct^{-1/2}G_{2t}\). Sum over images. On \(|v|\le4\sqrt{T\Lambda}\) the exponential multiplier is bounded, giving \(C\omega\sqrt T\) for the integral of \(|v|\e^{|v|^2/(8t)}\) against the absolute difference measure there. Outside, dominate by \(2G_T\) and extract \(\e^{-|v|^2/(8T)}\le\e^{-2\Lambda}\); the remaining Gaussian integral is \(O(\sqrt T)\). This proves \eqref{pert}.

\paragraph{Accumulation of the one-block errors.} Let \(\mu_i\) be the endpoint measure after \(i\) renormalized blocks, including the accumulated history in the weights, and \(\mu_0\) the point mass at \(x\). Each \(\mu_i\) has mass at most one. Fix \(J=\lfloor c_*\omega^{-2}\rfloor\) for a small constant \(c_*>0\), and take \(L^2\ge100(B_0+1+J)T\). For any fixed real \(B\in[B_0,B_0+1]\) let \(A_i=\|\mu_i*G_{BT}^L\|_\infty\). Telescoping
\(\mu_i*G_{(B+j-i)T}^L\) from \(i=0\) to \(j\le J\), applying \eqref{pert} conditional on each history, gives
\[
 (\mu_j*G_{BT}^L)(y)
 \le G^L_{(B+j)T}(y-x)
 +C\omega\sum_{0\le i<j}
 l_i^{-1/2}\min\{(l_i T)^{-3/2},A_i\},\qquad l_i=B+j-1-i .
\]
For clarity, the telescoping difference at step \(i\) is
\[
 \left(\mu_{i+1}*G^L_{l_iT}\right)(y)
   -\left(\mu_i*G^L_{(l_i+1)T}\right)(y).
\]
Condition on the entire path already generated, apply \eqref{pert} at \(w=y-X(iT)\), and integrate that history with its original renormalized weight. No completed transition is used as the law of a later history. The error convolves \(\mu_i\) with \(G_{4l_iT}^L\), controlled either by its heat supremum or by the heat semigroup from \(BT\). No Markov assumption on the endpoint law is needed. Inductively \(A_j\le C'((B+j)T)^{-3/2}\): one of \(l_i,B+i\) is at least \((B+j)/2\), and \(\sum l_i^{-1/2}\le2\sqrt j\). Take \(C'\) twice the constant in the free heat bound and then \(c_*\) small to absorb the error. Substitution back bounds the error alone by \(C\omega\sqrt j((B+j)T)^{-3/2}\).

Set \(K_*=MJ\). For \(B_0 M\le k\le K_*\), leave \(BM=k-jM\) free legs at the end, where \(j=\lfloor k/M\rfloor-B_0\). Thus
\begin{equation}\label{sharpconn}
 K^L_{\cA,k}(x,y)\le
 \e^{-rk+rBM}\left[G^L_{k\beta}(y-x)+C\omega\sqrt{k/M}\,q_k\right].
\end{equation}
In particular this is at most \(Cq_k\e^{-rk}\), since \(rBM=O(Mu\Lambda)=o(1)\). For \(k<B_0 M\) obtain the latter estimate directly from the free bound. For longer paths \(k>K_*\) smooth only the final \(K_*\) legs conditional on the preceding history and apply \eqref{mass} to that prefix. The prefix contributes at most
\(\e^{-r(k-K_*)+rM}\). Multiplication by \(z^k\) proves \eqref{conn}. The integer cutoffs here depend on \(\beta\), never on \(L\).

\section{A lower bound on the density of the normal gas}\label{sec:density}
For decay we needed to eliminate long open paths. For the density the inequality goes in the other direction: we must retain enough closed paths. In particular, the factor \(\e^{bk}\) can be very large at the lengths that matter. We compare it with an exponential estimate for the survival weight \emph{before} expanding the small residual cost.

\begin{prop}\label{prop:den}
At \(z=\e^{b_0}\) one has
\begin{equation}\label{denbound}
 \lambda^3\liminf_{L\to\infty}\rho_L(z)\ \ge\ Z-Cu^{2/3}.
\end{equation}
\end{prop}
\begin{proof}
\textbf{One leg in the presence of a bath.}
The partition ratio \(R_\cA(\gamma)\) is the mean Boltzmann weight against all background loops when a leg \(\gamma\) is added. We first need to show that the bath does not suppress this leg too strongly.
Given any history \(\cA\) and any leg \(\gamma\), marking and the union bound give
\[
 1-R_\cA(\gamma)\le
 \sum_{n\ge1}z^n\int\nu_{n,L}(\dd\xi)\,f(\gamma,\xi)\mathcal W_\cA(\xi).
\]
Expand the defect by an upper sum over the \(n\) legs hit. Cyclic invariance under integer-leg shifts cancels \(1/n\). Let \(H=\lfloor u^{-1}\rfloor\). The reason for this split is simple: \(z^n\le \e^{4Z}\) up to \(H\), whereas even the ideal sum would diverge if we used this comparison for all lengths. For \(n\le H\) drop all weights except the activity and defect, calling the resulting sum
\[
 J_{\rm s,L}(\gamma)=
 \sum_{n\le H}z^n\int_{Q_L}\dd y\int W^{n\beta,L}_{yy}(\dd\xi)\, f(\gamma,\xi_0).
\]
For \(n>H\) drop the weight of the hit leg and its interaction with the connector, retaining \(\mathcal W_\cA\) of the other \(n-1\) legs by \eqref{cocycle} (order the connector first). Apply \eqref{conn} to this connector at its prescribed endpoints. Integrate the hit leg as free motion with root integrated. This last integral on the torus is at most
\[
 B(\gamma)=\int_{\R^3}\dd y\,\E_y f_{\R^3}(\gamma,Y)
\]
for any continuous lift of \(\gamma\), where \(Y\) has one leg. Indeed, expand the defect over potential images by the union bound, then unfold. The remaining fugacity \(z\) is bounded, and
\[
 \sum_{n>H}\min(n-1,K_*)^{-3/2}\e^{-h(n-1)}
 \le C(H^{-1/2}+K_*^{-3/2}h^{-1})
 \le C(u^{1/2}+u^{2/3}\Lambda^{3/2})\le C\delta .
\]
Consequently, uniformly in the history,
\begin{equation}\label{leg}
 R_\cA(\gamma)\ge(1-J_L(\gamma))_+,\qquad
 J_L=J_{\rm s,L}+C\lambda^{-3}\delta B .
\end{equation}
Only bath survival, not survival against the history itself, is bounded below in \eqref{leg}.

For any fixed lifted leg, \(J_L\to J=J_{\rm s}+C\lambda^{-3}\delta B\), with the short-loop sum on \(\R^3\). For each of the finitely many lengths the zero-image root integral converges: for a fixed bridge shape the possible hit roots form a bounded set and its lattice translates eventually do not overlap. The union bound by the whole-space root integral gives domination. A nonzero winding \(m\) gives a translated bridge with linear drift and a return factor \(q_n\e^{-L^2|m|^2/(4n\beta)}\). The root volume is at most \(C(1+\mathrm{diam}(\gamma)+\mathrm{diam}(\xi^{\rm centered})+L|m|)^3\), by unfolding, so these terms vanish in sum. Here the centered path is a zero-image bridge.

Under unrestricted tag motion or any normalized free \(k\)-bridge, for each tag leg,
\begin{equation}\label{Jmean}
 \E J(\gamma)\le (2Z+C\delta)u .
\end{equation}
Indeed \(\E B\le C\beta\) by cell balls, and the individual probe upper bound of Section \ref{sec:enc} gives
\(2u(1+C\sqrt u)\sum_{n\le H}z^n n^{-3/2}\) for the short part. The sum is at most \(Z+C\sqrt u\) since \(z^n-1\le Cun\) up to \(H\). All these estimates hold without an \(L^1\) norm of the potential.

\paragraph{Returning to a closed tag.}
Telescope the partition-function ratios \(R\) over the individual tag legs using \eqref{leg}, with all previous legs as history. In the density formula retain zero spatial winding. For every finite cutoff \(D\), by Fatou's lemma and eventual equality of the direct and projected self-interactions on each fixed path,
\begin{equation}\label{F}
 \lambda^3\liminf_L\rho_L(z)\ge
 \sum_{k\le D} k^{-3/2}z^k F_k,\quad
 F_k=\E^\circ_k\left[\e^{-S(X)}
 \prod_{i<k}(1-J(X_i))_+\right].
\end{equation}
The index \(i\) starts at zero. The factors are invariant under translation and inversion. For an unrestricted \(M\)-block with the same weight as in \(F_M\), let \(K(x)\) be the weighted displacement density. It is even, \(0\le K\le G_{M\beta}\), and its mass \(\bmss\) satisfies
\begin{equation}\label{blocklower}
 \bmss\ge1-(4Z+C\delta)Mu,\qquad
 -M^{-1}\log \bmss\le 4Zu+Cu^{4/3}.
\end{equation}
Use the union bound, \eqref{Jmean}, the open self upper bound, and \(Mu=O(\delta)\). Indeed, if \(x=(4Z+C\delta)Mu\), then
\(-\log\bmss\le x+Cx^2\) for small \(u\), and \(x^2/M=O(u^{4/3})\).
The logarithmic estimate is needed: expanding the survival of an entire \(k\)-cycle to first order fails for \(ku\gg1\).

\paragraph{Closing a chain of almost free blocks.}
The issue is that a lower bound on the total weight of an open block does not control its return density. A symmetry of the displacement kernel resolves this: inversion makes its Fourier transform real. We take an even number of blocks, so that its power is nonnegative even if the transform changes sign.

For an even \(0\le K\le G_T\) with mass \(\bmss=1-\alpha\) close to one and \(P_0=K/\bmss\), one has
\[
 \|P_0^{*j}\|_\infty\le C(jT)^{-3/2}\quad(j\ge1),\qquad
 (P_0^{*j}*G_t)(0)\ge(1-C\alpha)G_{jT+t}(0)
 \quad(j\ge2\text{ even},\ t\ge0).
\]
Here \(G_0\) is the unit point mass. Scale to \(T=1\). The real characteristic function \(\psi\) is at least \(A-\alpha(1-A)/\bmss\) with \(A=\e^{-|v|^2}\), since the removed mass is \(\alpha\). For even \(j\),
\(\psi^j\ge A^j-j(\alpha/\bmss)|v|^2A^{j-1}\) by the supporting line at \(A\). Integrating against \(\e^{-t|v|^2}\) gives relative error at most
\(\frac{3j\alpha}{2\bmss}(j+t)^{3/2}/(j-1+t)^{5/2}\le C\alpha\).
For the upper bound use \(\|P_0-G_1\|_1\le2\alpha\) and \(P_0\le G_1/\bmss\). They give a uniform positive lower bound on directional variances by truncating the Gaussian second moment on a fixed ball, and a uniform fourth moment. Thus \(0\le\psi\le1-c|v|^2\) on a small fixed ball about zero. Outside it, \(|\psi|\le A+2\alpha\le1-c'\) for small enough \(\alpha\). Plancherel bounds \(\int|\psi|^2\); integrate separately on the two regions for \(j\ge2\) to get \(\int|\psi|^j\le Cj^{-3/2}\). Inversion and the direct bound for \(j=1\) finish the estimate.

\paragraph{Restoring cross-block interactions by defects.}
For \(k\ge2M\) retain the weights of \(\ell=2\lfloor k/(2M)\rfloor\) successive full blocks only; leave \(s=k-\ell M<2M\) legs free. The retained weight has mean \(\bmss^\ell D_k/q_k\) on the free bridge, where
\(D_k=(P_0^{*\ell}*G_{s\beta})(0)\ge(1-CMu)q_k\).
Divide the retained weight by its mean to obtain a probability \(Q_k\) on closed paths. This is the law of the free bridge biased by the interactions kept inside blocks. We estimate all omitted interactions in this probability law. Consider an omitted pair with shorter circular gap \(m\le k/2\). To bound its defect under \(Q_k\), cut the two marked legs at corresponding \(\tau\)-pieces as in Section \ref{sec:enc}. Drop the normalized weights in at most two blocks containing those legs at cost \(\bmss^{-2}\). Each of the two connecting arcs has duration \(d\beta-\tau\), \(d=m\) or \(k-m\). Its displacement density is a convolution of complete normalized blocks with free increments. If at least half its time is free, take the free heat supremum; otherwise use the convolution estimate for the complete blocks. Either gives \(C q_d\). This disintegration follows by conditioning at the block boundaries and marked slice endpoints: the remaining weights depend only on increments, closure fixes their total displacement, and all unmarked blocks lie entirely within one arc or the other. The normalizer is the convolution density \(D_k\) at zero. Thus the expected defect of the pair is at most
\[
 \frac{C \bmss^{-2}}{D_k}\, q_m q_{k-m}\,P\,8\pi\tau a(\tau)
 \le C u m^{-3/2}.
\]
This uses the slice defect, not the potential energy, which could be infinite. A remainder leg's missing factor costs at most \(Cu\) in expectation: leave that leg free and bound the complementary arc by \(Cq_{k-1}\), then use \eqref{Jmean} for motion.

For \(m<M\) at most \(\ell m+s\) starting legs give omitted pairs; for \(m\ge M\) at most \(k\). Thus the sum of the pair losses, including a harmless overcount at half the period, is bounded by
\[
 Cu\left[\ell\sum_{m<M}m^{-1/2}+s\sum_{m<M}m^{-3/2}
                   +k\sum_{m\ge M}m^{-3/2}\right]
 \le Cu\left(k/\sqrt M+M\right).
\]
The extra \(s\) single-leg defects obey the same bound. Applying the union bound \emph{under the normalized tilt} gives
\begin{equation}\label{cross}
 F_k\ge \bmss^\ell\big[1-Cu(k/\sqrt M+M)\big].
\end{equation}
Indeed, if the union estimate is negative use \(F_k\ge0\); otherwise multiply by \(D_k/q_k\ge1-CMu\). By \eqref{blocklower}, \(z^k \bmss^\ell\ge\e^{-Ckh}\). Since \(u/\sqrt M\le h\), the inequality \(\e^{-Ckh}\ge1-Ckh\) gives \(z^k F_k\ge1-C(Mu+kh)\) for \(k\ge2M\). For \(k<2M\) the pair upper bound on the free bridge and \eqref{Jmean} give \(z^k F_k\ge1-Cku\).

\paragraph{The cycle weights used in the Letter.}
The same zero-winding restriction and Fatou argument that gave \eqref{F} work separately for each fixed \(k\) in \eqref{cycles}. We have thus shown
\begin{equation}\label{cyclebound}
 \liminf_{L\to\infty}A_{k,L}(b_0)\ge \e^{b_0 k}F_k\ge
 \begin{cases}
  1-Cku,&1\le k<2M,\\
  1-C(Mu+kh),&k\ge2M.
 \end{cases}
\end{equation}
The bounds need not be positive for very long cycles; positivity of the exact weights still allows us to drop that tail. In \eqref{F} take \(D=\lfloor h^{-1}\rfloor\) at fixed \(\beta\). The short loss, the longer-cycle losses and the omitted ideal tail are together bounded by
\[
 C\big(u\sqrt M+Mu/\sqrt M+h\sqrt D+D^{-1/2}\big)
 \le Cu^{2/3}.
\]
This proves Proposition \ref{prop:den}.
\end{proof}

\subsection{The normal-state density curve in Fig.~1 of the Letter}\label{sec:profile}
The lower bound has a two-sided extension away from the cancellation point. Let \(0\le b=\log z\le b_0\), \(s=4Zu-b\), and \(g(s)=\sum_{k\ge1} k^{-3/2}\e^{-sk}\). With the thermodynamic limit taken first,
\begin{equation}\label{two}
 g(s)-Cu^{2/3}\ \le\ \liminf_L\lambda^3\rho_L(\e^b)
 \ \le\ \limsup_L\lambda^3\rho_L(\e^b)
 \ \le\ g(s)+Cu^{2/3}\Lambda^{3/2}.
\end{equation}
For the lower bound repeat the argument at this \(b\): \eqref{leg}--\eqref{blocklower} are uniform, and \(z^k \bmss^\ell\ge\e^{-sk-Ckh}\) for block mass \(\bmss\). The same summed errors work with an extra factor \(\e^{-sk}\le1\).

For the upper bound, the tail beyond \(K_*\) is \(O(K_*^{-3/2}/h)=O(u^{2/3}\Lambda^{3/2})\) by \eqref{conn}. Up to \(B_0 M\) use the free density comparison. At fixed \(\beta\) its thermodynamic excess over the corresponding terms of \(g(s)\) is at most \(Cu\sum_{k\le B_0M}k^{-1/2}\), since \(\e^{4Zku}-1\le Cku\) there. For the intermediate terms apply \eqref{sharpconn} on the diagonal and let \(L\to\infty\) at these finitely many lengths. Relative to \(k^{-3/2}\e^{-sk}\), the excess factor is at most
\[
 C\left(hk+Mu\Lambda+\omega\sqrt{k/M}\right),
\]
since \(b-r=-s+C_0h\), \(hK_*=O(1/\Lambda)\), and \(\omega\sqrt{K_*/M}=O(1)\). The total error is at most
\[
 C\left(u\sqrt{B_0M}+h\sqrt{K_*}
 +Mu\Lambda/\sqrt{B_0M}+(\omega/\sqrt M)\log(2K_*)\right)
 \le Cu^{2/3}\Lambda^{3/2}.
\]
This proves \eqref{two}. In particular if \(s/(u^{4/3}\Lambda^3)\to\infty\) in this interval, the scaled density deficit in either thermodynamic envelope is
\[
 Z-\lambda^3\rho_{\rm env}=2\sqrt{\pi s}\,(1+o(1)).
\]
Here \(g(s)=g_{3/2}(\e^{-s})\), so the last step is precisely \eqref{cusp}. For the scaled horizontal coordinate \(x=b/(4Zu)\) in the Letter and \(x\) fixed in \([0,1)\), the test \(0\le b\le b_0\) holds for small enough \(u\). We obtain
\begin{equation}\label{profile}
 \frac{Z-\lambda^3\rho_{\rm env}}{4\sqrt{\pi Zu}}
 =\sqrt{1-x}+O\!\left(u^{1/6}\Lambda^{3/2}\right),
 \qquad 0\le x<1\quad\text{fixed}.
\end{equation}
By \eqref{ideal} and \eqref{cusp} the corresponding ideal expression tends to \(\sqrt{-x}\) for fixed \(x<0\). At \(x=0\) the ideal endpoint is understood from below after the volume limit. The two curves are for different gases: on the ideal curve \(u>0\) is the reference scale of the interacting gas, not the scattering length of the ideal gas divided by \(\lambda\).

At \(b=b_0\), \(1-x\) is of order \(u^{1/3}\) and the error in \eqref{profile} is no longer small compared with the quantity of interest. The proof of the temperature bound uses the sharper one-sided estimate \eqref{denbound} there, not a continuation of the plot to the transition.

\section{From grand-canonical decay to fixed particle number}\label{sec:canon}

At fixed temperature and volume, the mean density increases with \(b\) because its derivative is the particle-number variance divided by the volume. Seiringer and Ueltschi~\cite[Sec.~II]{SU} use this fact to pose a density test at \(z<1\). We require a version that also works at \(z>1\) and in a periodic box at \emph{exactly} \(N\) particles. Monotonicity alone is insufficient for the second step.

\begin{prop}[Canonical density test]\label{prop:canon}
Fix \(\beta,\rho\) and \(b_0<b_1\). Assume the pressure and number-moment bounds of Sec.~\ref{sec:law} in a neighborhood of the activity range, and the open-path bound \eqref{kernel} uniformly for \(b\le b_1\) and arbitrary earlier paths. Then
\begin{equation}\label{test}
 \rho < \liminf_{L\to\infty}\rho_L(\e^{b_0})\quad\Longrightarrow\quad m^+(T,\rho)=0.
\end{equation}
\end{prop}

\noindent\textit{Strategy.} First find an activity where fixing the particle number costs arbitrarily little free energy per unit volume. Then use the open-path estimate for all moments of a translation observable. This controls the conditional expectation at that particle number. Dividing a one-body bound directly by the probability of the number sector would not suffice.

\subsection{Cost of conditioning on the particle number}
\paragraph{Boundary effects.}
Let \(P_L(b)=V^{-1}\log\Xi_{Q_L}(\e^b)\). Embed the Dirichlet cube of side \(L-2R\) in the torus, with fixed \(R>R_0\). Loops confined to the cube have exactly Dirichlet weights. Denote by \(N_{\rm out}\) the total number of legs in loops not confined. By \eqref{camp},
\[
 V^{-1}\E N_{\rm out}=
 V^{-1}\sum_{k\ge1}\e^{bk}\int_{Q_L}\dd x
 \int W^{k\beta,L}_{xx}(\dd X)\,\mathcal W_\varnothing(X)
 \ind_{\{X\text{ not confined}\}}=o(1).
\]
Indeed the tail is bounded by the summable diagonal of \eqref{kernel}. At each fixed length drop the weights other than activity: nonzero winding has vanishing return density, and for each continuous zero-image bridge the fraction of roots giving exit tends to zero. All bounds are uniform in \(b\le b_1\).

Penalize each such configuration by \(\e^{-A N_{\rm out}}\), \(A>\max(0,b_1)\). Jensen bounds the log partition loss by \(A\E N_{\rm out}\). In the penalized sum drop all interactions involving escaping loops and bound these loops by the ideal exponential series at activity \(\e^{b-A}<1\). Its log contribution is \(o(V)\) by the same fixed-length argument and ideal domination. Thus periodic and embedded Dirichlet log partitions differ by \(o(V)\). Dropping the interactions of escaping loops \emph{before} penalization would not justify this step at \(b>0\).

Let \(P_d^{\rm box}(b)=(d+2R)^{-3}\log\Xi_{D_d}(\e^b)\) for the Dirichlet cube of side \(d\). Packing boxes with gaps \(2R\) in a larger Dirichlet cube, restricting paths and using the product expansion, gives
\(\liminf_{s\to\infty}P_s^{\rm box}(b)\ge P_d^{\rm box}(b)\) for every \(d\). Hence \(P_d^{\rm box}\to P=\sup_d P_d^{\rm box}\), finite by the pressure bound. Also \(P_L\to P\). Convergence of the box pressures is uniform on each compact subinterval of \((-\infty,b_1]\): their derivatives are bounded there for large \(d\) by convexity and the uniform pressure bound slightly above \(b_1\) (no decay needed above \(b_1\)).

\paragraph{Subexponential cost of fixing the number.}
The finite-volume derivative is \(P_L'(b)=\rho_L(\e^b)\). The periodic tangent inequality gives
\(P(b_1)-P(b_0)>\rho(b_1-b_0)\).
Thus for every sufficiently large fixed \(d\), some \(b_d\le b_1\) gives mean number \(\rho(d+2R)^3\) in the Dirichlet box, by convexity and continuity. A fixed lower bound on \(b_d\) follows by domination of the mean by the ideal Dirichlet density at a sufficiently small activity, using the marked expansion. Pack \(m=\lfloor L/(d+2R)\rfloor^3\) such boxes in the torus. If \(S_m\) is the sum of their independent counts at \(b_d\), restriction to these boxes yields
\[
 \mathbb P_{L,b_d}(\mathcal N=N)\ge
 \exp\{m(d+2R)^3 P_d^{\rm box}(b_d)-V P_L(b_d)\}\,
 \mathbb P(S_m=N).
\]
At fixed \(d\), \(N/m\to\rho(d+2R)^3\). The box count has exponential moments near zero and positive probabilities at 0 and 1. Exponentially tilt by a parameter tending to zero so the mean is exactly \(N/m\), possible by positive variance. Undoing the tilt costs \(\exp(o(m))\). Under the tilt the point probability is asymptotic to \(1/\sqrt{2\pi m\sigma_d^2}\) with \(\sigma_d^2\) the untilted variance. Indeed in Fourier inversion the centered characteristic function is \(1-\sigma_{\rm tilt}^2 t^2/2+O_d(|t|^3)\) uniformly near zero; off a neighborhood in \([-\pi,\pi]\) its modulus is uniformly below one by the masses at 0 and 1. Rescale by \(m^{-1/2}\) and use the Gaussian bound near zero. Thus
\begin{equation}\label{prob}
 \limsup_{L\to\infty,\,N/V\to\rho}
 \frac{-\log\mathbb P_{L,b_d}(\mathcal N=N)}{V}
 \le P(b_d)-P_d^{\rm box}(b_d)\ \xrightarrow[d\to\infty]{}\ 0 .
\end{equation}

\subsection{Controlling an off-diagonal observable}
The observable of interest has a simple form in momentum space:
\[
 X_w=\sum_p\cos(p\cdot w)\,n_p,\qquad
 \frac{\langle X_w\rangle_{L,N}}{V}=\gamma_{L,N}(w).
\]
Pairing \(p\) with \(-p\) uses reflection symmetry. We bound an exponential moment of \(X_w\), so that a small probability of the chosen number sector enters through its logarithm divided by \(V\).

\paragraph{Factorial kernels.}
At \(b_d\), let \(G^{(j)}\) denote the grand factorial density matrix, of trace \(\E(\mathcal N)_j\) using falling factorials. Its path representation sums over endpoint permutations and \(j\) open paths, of respective positive lengths \(k_i\), with weights \(\prod_i z^{k_i}\) times \(\mathcal W_\varnothing(\bigsqcup_i X_i)\). Indeed cutting a permutation at its \(j\) marked labels leaves ordered strings of unmarked labels joining the endpoints. With \(n\) labels in total the choice and arrangement of the internal labels has multiplicity \((n-j)!/(n-\sum_i k_i)!\), cancelling the factorial normalization except on the closed bath. Summing that bath gives the ratio in \(\mathcal W_\varnothing\). By \eqref{cocycle} integrate the last string first, with the preceding strings as history, apply \eqref{kernel}, and repeat. Thus
\[
 0\le G^{(j)}(x;y)\le
 \sum_{\pi\in S_j}\prod_{i=1}^j D_L(x_i-y_{\pi(i)}),\qquad
 D_L(w)=C_\beta'\sum_{m\in\Z^3}\e^{-c_\beta|w+Lm|}.
\]
There is no claim of operator order. The right hand side is the factorial kernel of the gauge-invariant quasifree state with independent geometric occupation numbers of means
\(d_p=8\pi C_\beta' c_\beta/(c_\beta^2+|p|^2)^2\),
\(p\in(2\pi/L)\Z^3\), by Fourier transformation and the geometric factorial moments. These means have bounded maximum and \(\sum_p d_p=V D_L(0)=O_\beta(V)\).

\paragraph{Canonical off-diagonal test.}
Put \(C_w=(\tau_w+\tau_{-w})/2\) for the translations and \(X_w=d\Gamma(C_w)\). For \(t>0\) small, the grand moment \(\langle\e^{tX_w}\rangle\) is bounded by its quasifree counterpart. To see this, first replace \(C_w\) by \(C_w\e^{\sigma\Delta}\), \(\sigma>0\). On the \(n\)-sector expand the tensor product of \(I+(\e^{t C_w\e^{\sigma\Delta}}-I)\). After averaging, the \(j\)-th contribution pairs \(G^{(j)}/j!\) against the tensor power of the parenthesized operator, whose kernel is nonnegative by its power series. The pointwise comparison applies. In fact for \(A_\sigma=\e^{tC_w\e^{\sigma\Delta}}-I\) the expansion is
\[
 \left\langle\e^{t\,d\Gamma(C_w\e^{\sigma\Delta})}\right\rangle
   =\sum_{j\ge0}\frac1{j!}\Tr\!\left[G^{(j)}A_\sigma^{\otimes j}\right].
\]
Although \(C_w\) need not be positive as an operator, each positive power of \(C_w\e^{\sigma\Delta}\) is a convex combination of translated heat kernels. This is the positivity needed in the trace pairing. Let \(\sigma\downarrow0\) by strong convergence in each sector and domination by \(\e^{t\mathcal N}\). The series and limit are valid for both states by their number moments.

Write \(s_p=d_p/(1+d_p)\), \(v_p=\cos(p\cdot w)\). The comparison log moment is
\[
 K(t)=\sum_p\log\frac{1-s_p}{1-s_p\e^{tv_p}},\qquad
 K'(0)=V D_L(w),\qquad
 K''(t)=\sum_p\frac{v_p^2s_p\e^{tv_p}}{(1-s_p\e^{tv_p})^2}\le C_\beta V
\]
on a fixed small interval, uniformly in \(d,L,w\). Here \(t\) is the source \(\eta\) of the Letter, not the temperature ratio. Keep just the \(N\)-particle sector and apply Jensen's inequality there:
\[
 \mathbb P_{L,b_d}(\mathcal N=N)\,
 \e^{t\langle X_w\rangle_{L,N}}\le
 \big\langle \e^{tX_w}\big\rangle_{L,b_d}\le\e^{K(t)} .
\]
Now \(\langle X_w\rangle_{L,N}=V\gamma_{L,N}(w)\) by translation and reflection invariance. Taking logarithms and dividing by \(tV\) gives
\begin{equation}\label{jensen}
 0\le\gamma_{L,N}(w)\le D_L(w)+C_\beta t
 -\frac{\log\mathbb P_{L,b_d}(\mathcal N=N)}{tV}.
\end{equation}
For a hard core the state in this comparison is extended by zero to the full bosonic Hilbert space. The continuous representative of the kernel is used: its Fourier series converges absolutely because the mode occupations sum to \(N\); positivity follows from the path representation. This also avoids any choice of pointwise versions for singular potentials. First take the thermodynamic upper limit, then \(d\to\infty\) in \eqref{prob}, then \(t\downarrow0\). Since \(D_L(w)\le C_\beta''\e^{-c_\beta d_L(0,w)/2}\) for \(L\ge1\), this proves \(m^+=0\) and establishes Proposition~\ref{prop:canon}.

\section{Temperature range and order of limits}\label{sec:temperature}
\begin{proof}[Conclusion of Theorem \ref{thm:main}]
Write \(\epsilon=a\rho^{1/3}\), \(t=T/T_0\). Exactly
\begin{equation}\label{convert}
 \rho\lambda^3=Zt^{-3/2},\qquad u=\epsilon t^{1/2}Z^{-1/3}.
\end{equation}
For \(1\le t\le2\), integrate the derivative of \(1-t^{-3/2}\) to obtain
\begin{equation}\label{window}
 Z-\rho\lambda^3=\frac{3Z}{2}\int_1^t s^{-5/2}\dd s
 \ge \frac{3Z}{2^{7/2}}(t-1),
 \qquad u^{2/3}\le 2^{1/3}Z^{-2/9}\epsilon^{2/3}.
\end{equation}
The gap on the left must be \emph{larger} than the error in \eqref{denbound}, because the desired test is \eqref{test}. Hence \(t-1>C_v\epsilon^{2/3}\) gives the strict density test by Proposition \ref{prop:den}, with \(C_v\) large and \(\rho\) small. For \(t\ge2\) and \(\beta\ge\beta_*\) the same holds by choosing the fixed \(\beta_*\) sufficiently large that the density error is less than \(Z(1-2^{-3/2})\).

For \(0<\beta\le\beta_*\), use \(z_0=2\rho\lambda^3\le1/2\) for small \(\rho\), and choose the upper test activity \(\sqrt{z_0}\). The free kernel bound suffices. Retain just the one-leg zero-image term in the marked density, use the union bound against the ideal loops as in \eqref{leg}, and pass to the thermodynamic limit. For a one-leg tag bridge and a specified leg of an \(n\)-bridge the integrated relative root volume for encounter is at most \(C_{\beta_*}\) in expectation: one ball of radius \(R_0\) plus both full-leg oscillations suffices, with bounded third moments by the Brownian bridge representation. Thus
\begin{equation}\label{hot}
 \liminf_L\rho_L(z_0)
 \ge z_0 q_1\left(1-C_{\beta_*}\sum_{n\ge1}z_0^n q_n\right)
 \ge 2\rho(1-C'_{\beta_*}\rho)>\rho.
\end{equation}
To justify summation, for a winding \(m\) the displacement drift per leg is \(Lm/n\); its cubic cost times \(q_n\e^{-|Lm|^2/(4n\beta)}\) is summable over \(m\), uniformly bounded in \(n,L\ge1\) at each fixed \(\beta\) by the Gaussian lattice sum (absorb the cubic into half the exponent). The factor \(z_0^n\) controls the rest. Section \ref{sec:canon} now applies in every case. All choices of \(\beta,\rho\) precede the limit \(L\to\infty\); neither a simultaneous box scaling nor an interchange of the critical and volume limits is used.
\end{proof}

\subsection{What a fixed choice of chemical potential would give}
Set \(x=b/(4Zu)\) at any fixed value in \([0,1)\). For \(t=1+A\sqrt{\epsilon}\) and \(A>0\) fixed, the two deficits to compare in \eqref{test} are
\[
 Z-\rho\lambda^3=\tfrac32 ZA\sqrt{\epsilon}+O(\epsilon),\qquad
 Z-\lambda^3\rho_{\rm env}=4\sqrt{\pi}Z^{1/3}\sqrt{1-x}\sqrt{\epsilon}+o(\sqrt{\epsilon})
\]
by \eqref{convert} and \eqref{profile}. Thus this test excludes order at those temperatures whenever
\begin{equation}\label{fixedx}
 A>\frac{8\sqrt{\pi}}{3Z^{2/3}}\sqrt{1-x}
 =C_{\rm H}\sqrt{\frac{1-x}{2}},\qquad
 C_{\rm H}=\frac{2^{7/2}\sqrt{\pi}}{3Z^{2/3}}.
\end{equation}
In particular \(x=1/2\) yields \(C_{\rm H}/2\). This is a sufficient threshold for the test, not a coefficient in the asymptotic expansion of \(T_c\). For the better power it is essential to control a choice of \(x\) approaching one, which is why \eqref{denbound} was derived separately.

\section{Positive order and the linear coefficient}\label{sec:cold}
These questions require different information from the exclusion argument. An upper bound permits the absence of order at every temperature. To establish order one instead needs a lower bound on the off-diagonal kernel at large distance. To determine the linear shift one must locate the phase boundary with a density error smaller than \(u/\lambda^3\).

\paragraph{A necessary condition for order.}
For bounded potentials, let \(\mathcal F_u(y)=\beta\lambda^3 f(\beta,y/\lambda^3)\), where \(f\) is the canonical thermodynamic free energy per volume and \(y=\rho\lambda^3\). If \(y=Z+o(1)\) and \(m^+>0\) along a dilute sequence, every supporting slope \(b_*\in\partial\mathcal F_u(y)\) satisfies
\begin{equation}\label{squeeze}
 4Zu-(C_0+1)u^{4/3}< b_*\le(4Z+o(1))u.
\end{equation}
For the lower bound, a supporting slope \(b_*\le b_1\) gives subexponential probability of \(N/V\to\rho\) at this fixed activity, contradicting the off-diagonal test. More explicitly,
\(\lambda^3 P(b_*)=\sup_{s\ge0}(b_*s-\mathcal F_u(s))\)
by maximizing the canonical terms in the grand sum. The exponential moment bound cuts the sum off at a sufficiently large multiple of \(V\); on this interval the maximum gives the rate by subsequence compactness and the canonical thermodynamic limit at positive limiting density. At zero limiting density, ideal domination with any fixed negative auxiliary log activity, then sending it to \(-\infty\), gives upper rate zero, attained by the vacuum. The supporting condition attains the supremum at \(y\), so \(-V^{-1}\log\mathbb P_{L,b_*}(\mathcal N=N)\to0\). This argument needs neither strict convexity nor differentiability.

For the other inequality, the free energy bounds of \cite{Sei,BBCD} give, uniformly for \(s\) in a compact neighborhood of \(Z\),
\[
 \mathcal F_u(s)=\mathcal F_0(s)+u\{2s^2-(s-Z)_+^2\}+o(u).
\]
The ideal free energy is constant for \(s\ge Z\) and no smaller elsewhere. Take the upper secant from \(y\) to \(Z+\eta\), first at fixed \(\eta>0\). The ideal contribution is nonpositive. Thus \(\limsup b_*/u\le4Z+\eta\); let \(\eta\downarrow0\). This locates the leading bare chemical potential of any such ordered sequence, not the location in temperature of that sequence. In particular the argument does not differentiate an \(o(u)\) remainder across a shrinking critical window.

\subsection{From a zero-mode lower bound to pointwise order}
Here is a separate canonical estimate on the cold side. It avoids an assumption of rotational symmetry in an infinite-volume state. Let \(y=\rho\lambda^3\ge Z\) stay bounded, write
\(m_p=\langle n_p\rangle_{L,N}\), \(x_0=\lambda^3m_0/V\), \(d_p^0=(\e^{\beta|p|^2}-1)^{-1}\) for \(p\ne0\), and put
\[
 E=\limsup_{L\to\infty,\,N/V\to\rho}
 \left[-\frac{\lambda^3}{V}\log Z_{L,N}+\zeta(5/2)\right],
\]
where \(Z_{L,N}\) is the periodic canonical partition function. For \(0\le E\le1\) we obtain
\begin{equation}\label{cold}
 \liminf_{L\to\infty,\,N/V\to\rho}\inf_{w\in Q_L}
 \left[\lambda^3\gamma_{L,N}(w)-2x_0+(y-Z)\right]\ge -C E^{1/3}.
\end{equation}
For bounded \(U\), \(E=O(u)\) by \cite{BBCD}. For every fixed potential here, including hard spheres, \(E=o(1)\) at fixed \(y\ge Z\) as \(u\to0\), by the box argument below. This is a sufficient test for strict pointwise order, not an assertion that its zero-mode premise holds.

\paragraph{Proof of \eqref{cold}.}
Let \(I=\{p\ne0:m_p<d_p^0\}\). Compare the canonical state, extended by zero to Fock space, with a uniform distribution on occupations \(0,\ldots,N\) of the zero mode and independent geometric modes at energies \(\beta|p|^2+\sigma\ind_I(p)\) for \(p\ne0\), \(0<\sigma\le1\). The Gibbs variational inequality for this comparison Hamiltonian and nonnegativity of the interaction give
\[
 \sigma\sum_{p\in I}(d_p^0-m_p)
 \le -\log Z_{L,N}+\log(N+1)+\log\Xi_{\rm exc}^0
 +\sum_{p\ne0}\left[\sigma d_p^0-
 \log(1+(1-\e^{-\sigma})d_p^0)\right].
\]
Here \(\Xi_{\rm exc}^0=\prod_{p\ne0}(1-\e^{-\beta|p|^2})^{-1}\); the bracket is nonnegative by differentiating in \(\sigma\). Indeed the comparison first gives the bracket sum on \(I\) alone. The reference state is strictly positive on the relevant subspace; for a core the kinetic form on the zero extension is used. After multiplication by \(\lambda^3/V\) the last sum tends to
\(\int_0^\sigma[Z-g(s)]\dd s\le C\sigma^{3/2}\), and the scaled excited log partition tends to \(\zeta(5/2)\). These Riemann sums follow by truncation at zero and infinity, using the integrable \(C|p|^{-2}\) bound near zero (the sum over a ball of radius \(b\) is \(O_\beta(b)\) after division by \(V\)) and exponential tails. Therefore the scaled deficit
\(D_L^-=(\lambda^3/V)\sum_{p\ne0}(d_p^0-m_p)_+\)
has upper limit at most \(E/\sigma+C\sqrt\sigma\). Choose \(\sigma=E^{2/3}\), or let \(\sigma\downarrow0\) if \(E=0\).

The scaled ideal excited kernel has lower bound \(-o_L(1)\) uniformly in \(w\). Indeed its first \(K\) heat terms are
\(\lambda^3\sum_{j=1}^K(G_{j\beta}^L(w)-1/V)\ge-\lambda^3 K/V\);
the absolute tail is bounded by its value at zero, tending to \(\sum_{j>K}j^{-3/2}\). Send \(L\to\infty\) and then \(K\to\infty\). Finally
\[
 \frac{\lambda^3}{V}\sum_{p\ne0}|m_p-d_p^0|= y-x_0-Z+2D_L^-+o_L(1).
\]
Subtract the absolute error from the ideal excited kernel and add \(x_0\) to get \eqref{cold}.

\paragraph{Box estimate for \(E\).}
Ideal domination gives \(E\ge0\). Fix a large \(\ell\) and pack cubes of side \(\ell\lambda\) with gaps \(2R\) as in Section \ref{sec:canon}. At fixed \(\beta\) allocate the exact total number using the two adjacent integers about \(N\) divided by the box count. Restrict to these boxes, so the product of their Dirichlet canonical partitions bounds the full partition from below. In the thermodynamic limit the mean count per box tends to \(y(\ell+2R/\lambda)^3\); then as \(u\to0\) only finitely many counts near \(y\ell^3\) arise for fixed \(\ell\). At each such count the scaled box partition converges to its ideal value: in units of \(\lambda\), at fixed heat time \(1/(4\pi)\), the interaction range shrinks to zero. For almost every set of distinct endpoints, independent three-dimensional bridges in a permutation term almost surely never coincide at synchronized times (a relative bridge avoids a point). On the compact time interval each pair then has strictly positive minimum distance. Dominated convergence applies to the finite permutation sum even for a hard core. Dividing by the scaled box volume including gaps and finally sending \(\ell\to\infty\) gives the ideal free energy at \(y\ge Z\), proving \(\limsup_{u\to0} E\le0\). This argument does not use an ideal-gas approximation for a thermodynamically long path.

\paragraph{Conditional consequence of the recent condensate claim.}
The unverified preprint of Price~\cite{Price} reports a thermodynamic-then-dilute mean-square condensate-fraction estimate for bounded repulsions and hard spheres. Its estimate would give \(x_0=y-Z+o(1)\) in thermodynamic envelopes for each fixed \(0<t=T/T_0<1\) by Cauchy--Schwarz. Equation \eqref{cold} then gives the stronger spatial statement
\begin{equation}\label{conditional}
 \liminf_{\rho\downarrow0}
 \liminf_{L\to\infty,\,N/V\to\rho}
 \inf_{w\in Q_L}\frac{\gamma_{L,N}(w)}{\rho}\ \ge\ 1-t^{3/2}.
\end{equation}
In particular this would prove a positive pointwise lower envelope for all sufficiently small densities at this \(t\), and \(\liminf_{\rho\downarrow0}T^+_{\rm od}/T_0\ge1\). This application is conditional on the long-distance transport argument in Ref.~\cite{Price}; neither Theorem~\ref{thm:main} nor \eqref{cold} depends on it. Neither a lower envelope nor cubic symmetry implies existence of the ordinary iterated limit. An unspecified \(o(1)\) error at fixed \(t\) cannot resolve \(t=1+O(\epsilon)\).

\subsection{Critical matching}
The classical field represents the part of the Bose field that is constant in imaginary time. Its two real components are the real and imaginary parts of a complex amplitude. The missing physical step is a comparison of \emph{critical densities}, not just convergence of field correlations at specified parameters. Here we derive the coefficient that such a comparison would imply.

Use the normalization of Refs.~\cite{AM,AMT}. With the classical action
\[
 \int\!\left(\tfrac12|\nabla\phi|^2+\tfrac{r_{\rm cl}}2\phi^2+
 \tfrac{g}{4!}(\phi^2)^2\right)\dd x,\qquad
 \phi^2=\phi_1^2+\phi_2^2 ,
\]
the formal static substitution \(\psi_0=\sqrt{2\pi}(\phi_1+i\phi_2)/\lambda\) and contact coupling \(4\pi a|\psi_0|^4\) in heat units give \(g=96\pi^2a/\lambda^2\). Indeed, inserting the static field into \(\beta\int (|\nabla\psi_0|^2+4\pi a|\psi_0|^4)\dd x\) makes the gradient coefficient \(2\pi\beta/\lambda^2=1/2\) and the quartic coefficient \(16\pi^3\beta a/\lambda^4=4\pi^2 a/\lambda^2=g/24\). Write \(\kappa\) for the interacting-critical minus massless-free variance divided by \(g\), with common ultraviolet subtraction. If a two-sided microscopic phase boundary with the requisite inversion satisfies
\begin{equation}\label{match}
 \rho_c(T)-Z/\lambda^3=(2\pi/\lambda^2)g\kappa+o(a/\lambda^4),
\end{equation}
then, writing \(t=T_c/T_0\), the density equation becomes
\[
 Z(t^{-3/2}-1)=192\pi^3\kappa u+o(u),
 \qquad u=\epsilon t^{1/2}Z^{-1/3}.
\]
The derivative of \(Zt^{-3/2}\) at one is \(-3Z/2\). This gives \(c=-128\pi^3\kappa/Z^{4/3}\). The classical simulation in \cite{AM} gives \(c\simeq1.32\), not a theorem. The torus limit of Ref.~\cite{NZZ} does not by itself give this thermodynamic critical matching.

The scale lost in the present estimate is explicit. Truncating the self and probe sums costs \(u/\sqrt M\) per leg. Counting only single failures and taking the logarithm of a block mass cost \(Mu^2\) per leg. Balancing gives \(h=u^{4/3}\), and the ideal tail at lengths beyond \(h^{-1}\) is of order \(\sqrt h\). To get an \(O(u)\) density error by this mechanism would require a residual of order \(u^2\), beyond what either error bound gives simultaneously. The error comparison constrains this argument only; it imposes no sign or value on the physical shift.

\subsection{A conditional sign criterion for the classical coefficient}
Suppose the identified \(O(2)\)-symmetric critical state has no constant term in its two-point function. Assume that its component correlations have the normalized spectral representation of the type in Lemma~4.3 of Ref.~\cite{FSS}, with a common probability measure \(\sigma\) of finite first moment:
\[
 G_{\rm cl}(x)=\langle\phi_i(x)\phi_i(0)\rangle
   =\frac{1}{4\pi|x|}\int_{[0,\infty)}\e^{-m|x|}\dd\sigma(m),
 \qquad i=1,2 .
\]
Use the same massless point subtraction \(1/(4\pi|x|)\) for both components. Since
\((1-\e^{-mr})/r\uparrow m\) as \(r\downarrow0\), monotone convergence yields
\begin{equation}\label{sign}
 -\kappa=\frac{1}{2\pi g}\int m\dd\sigma(m).
\end{equation}
The right side is positive exactly when \(\sigma((0,\infty))>0\). At momentum magnitude \(p>0\),
\[
 1-p^2\widehat G_{\rm cl}(p)
   =\int\frac{m^2}{p^2+m^2}\dd\sigma(m)
   \le\frac{1}{2p}\int m\dd\sigma(m).
\]
Consequently one strict deficit at \(p=dg\), \(d>0\), would give
\(-\kappa\ge(d/\pi)[1-(dg)^2\widehat G_{\rm cl}(dg)]\).
This argument neither identifies the microscopic critical state with such a field nor establishes a strict deficit for the relevant limiting measure. Its role is to separate the sign question from density matching.

\clearpage
\section{Scope of the formal checks}\label{sec:checks}
The source archive includes four Lean 4 files. The following checks concern finite inequalities or deterministic implications. In particular the induction in \notecheck{Smoothing.lean} assumes an inequality of the form derived from the heat-kernel comparison; it does not construct a Brownian motion.

\begin{description}
\item[\notecheck{BathOverlap.lean}] Union and two-term Bonferroni bounds for products of survival factors, and the scalar variance comparison used in Sec.~\ref{sec:enc}.
\item[\notecheck{Insertion.lean}] The single-failure selection, separation of the three losses, absorption of the term proportional to \(p\), and iteration of a mass contraction.
\item[\notecheck{Smoothing.lean}] A finite displacement comparison, the total variation bound under a near-free majorant, and the induction for the smoothed density under the stated recurrence and row-sum hypotheses.
\item[\notecheck{Envelope.lean}] The finite cosine-sum estimate underlying \eqref{cold}, and the lower bound \(u/\sqrt M+Mu^2\ge u^{4/3}\) for the sum of the two error allowances. The latter is not a lower bound on the true physical error.
\end{description}
All 14 declarations were checked with Lean 4.19.0 and mathlib v4.19.0.
The axiom reports list only propositional extensionality, classical choice, and quotient soundness.
The Wiener integrals, spectral estimates, thermodynamic arguments, and Theorem~\ref{thm:main} are not formalized. The analytic derivation and code were developed using the reported model OpenAI 6.3 Astra with Persistent thinking; independent verification of the continuum proof is needed.

\begingroup
\small\raggedright\setlength{\bibsep}{4pt}
\bibliographystyle{apsrev4-2}
\bibliography{bose}
\endgroup